\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{26,51,74}
\definecolor{sea}{RGB}{0,93,88}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={A rational series for the growth exponent of three-dimensional loop-erased random walk},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Brownian reconstruction, escape probabilities and effective bounds},
bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\Dist}{d_{\mathrm H}}
\newcommand{\BL}{d_{\mathrm{BL}}}
\newcommand{\barD}{\overline{D}}
\newcommand{\Cstar}{C_*}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\atlas}[1]{\href{https://www.proofatlas.ai/open-problems/\#problem-exact-growth-exponent-of-the-three-dimensional-loop-erased-random-walk}{#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\wcap}{Cap}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\Lip}{Lip}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A rational series for the growth\\[4pt]
exponent of three-dimensional\\[4pt] loop-erased random walk\par}
\end{center}

\begin{abstract}
We give an exact series solution to the three-dimensional loop-erased random walk growth exponent problem. The exponent is also the almost sure Hausdorff dimension of the limiting range. Our series has rational partial sums determined by terminating tests, with error at most $2^{-j}$ at level $j$. Neither the constants in an escape asymptotic nor a threshold for lattice convergence enter the tests.

The argument uses recovery of the Brownian trace by adjoining loops from an independent soup. An explicit approach distance in a hitting estimate lets us replace loop intersections by continuous tests. We obtain finite rational approximations to the limiting range law in bounded Lipschitz distance. Concatenating separated paths relates two probabilities for this law to the escape exponent. Earlier asymptotics already imply an absolutely convergent series and computability in an existence sense. Here we specify a stopping rule with a proved error bound. The construction gives no elementary closed form.
\end{abstract}

\section{The exponent and the series}\label{intro}
\sectionmark{The exponent}

Let $X$ be simple random walk on $\Z^3$ from the origin and stop it at the first exit from the open Euclidean ball of radius $R$. Keep a list of distinct vertices, initially just the origin. At each step append a new vertex, or if the vertex is already present, delete everything after its earlier occurrence. Write $K_R$ for the final list, including the exit point, and $M_R$ for its number of edges. Shiraishi \cite{growth,dim} proved the existence of
\begin{equation}\label{defbeta}
             \beta=\lim_{R\to\infty}\frac{\log\E M_R}{\log R}
                   \in(1,5/3]
\end{equation}
and identified it with the Hausdorff dimension of the scaling limit. The exact value is the subject of \atlas{ProofAtlas entry 395} in the January 1, 2027 ranking \cite{atlas}.

\begin{thm}[Rational series]\label{main}
Let $b_j$ be the rational numbers defined by the finite tests of Section~\ref{answer}. Each test terminates, and
\begin{equation}\label{series}
       \boxed{\displaystyle\beta=b_1+\sum_{j=1}^{\infty}
                             (b_{j+1}-b_j),\qquad
                    |b_j-\beta|\le2^{-j}.}
\end{equation}
The absolute tail starting with $b_{j+1}-b_j$ is at most $3\cdot 2^{-j}$.
\end{thm}

The main issue is how to recognize a sufficiently accurate approximation. In the proof we construct intervals containing $\beta$ from the law of the scaling limit. Their widths are themselves observable to arbitrary accuracy by finite tests. The proof that arbitrarily small intervals occur uses several estimates with unknown constants. Their \emph{validity} as enclosures uses specified factors. We keep these two uses of estimates separate throughout.

\subsection{An effective form of Brownian reconstruction}

Write $D=B(1)\subset\R^3$, $\cH$ for the nonempty compact subsets of $\barD$ with Hausdorff distance $\Dist$, and $K$ for the limiting random range of $R^{-1}K_R$. We identify a finite lattice path with its vertex set when taking distances. Write $\nu=\cL(K)$. For probability laws on $\cH$ put
\[
    \BL(\mu,\mu')=\sup_{\substack{0\le f\le1\\ \Lip f\le1}}
                   \left|\int f\dd\mu-\int f\dd\mu'\right|.
\]
A rational law is a finite list of nonempty finite sets of rational points in $\barD$ with nonnegative rational masses summing to one.

\begin{thm}[Range law]\label{lawthm}
Given a positive rational tolerance one can specify a rational law within that tolerance of $\nu$ in $\BL$ by a terminating procedure. More generally one can enclose the expectation of a bounded Lipschitz test with given bounds and effective evaluation on finite rational sets. The procedure uses no rate for convergence of the lattice paths.
\end{thm}

This second theorem has a use beyond the exponent. In Section~\ref{compact} we give a finite family of inequalities certifying the desired accuracy of a law and extend the construction to simultaneous observations after adding Brownian loops at different intensities. The argument also explains a difficulty with direct inversion. The operation that adjoins a given loop when it intersects a compact set can change abruptly under an arbitrarily small perturbation of that set. Uniqueness of the inverse law alone gives no prescription for enclosing such a discontinuous integral.

\subsection{What was already implied by escape asymptotics}

Let $W_R$ be an independent ordinary walk stopped like $X$, and put
\[
 E_R=\PP\{W_R[1,\tau_R]\cap K_R=\varnothing\},
       \qquad \alpha=2-\beta ,
\]
where $\tau_R$ is the exit time of $W_R$. Li and Shiraishi \cite[Theorem 1.2]{one} give constants $c,\delta>0$ such that
\begin{equation}\label{sharp}
                E_{2^n}=c\,2^{-\alpha n}(1+O(2^{-\delta n})).
\end{equation}
This result already has consequences for series and computability that are worth making explicit.

For any integer $R$ the escape probability is rational. The current simple list, including the walk tip, moves on a finite state space until absorption. The probability of surviving many steps goes to zero geometrically in blocks, since a prescribed sufficiently long run in a coordinate direction leaves the ball from every point. Thus the absorbing probabilities are obtained by a nonsingular linear system with rational entries. Conditional on each final list the ordinary avoidance probability is obtained in the same way. Prescribing two opposite straight paths shows $E_R>0$.

Consequently the numbers
\[
           v_n=2+\log_2(E_{2^{n+1}}/E_{2^n})
\]
have rational enclosures of arbitrary accuracy, uniformly in $n$. By \eqref{sharp}, $v_n-\beta=O(2^{-\delta n})$. Choosing rationals $w_n$ within $2^{-n}$ of $v_n$ already gives an absolutely convergent telescoping series for $\beta$. There also exist integers $a,b>0$ such that $|w_n-\beta|\le a2^{-n/b}$ for all $n\ge1$. Fixing any such pair in a procedure proves the existence of an algorithm for $\beta$ in the classical sense of a computable real. The asymptotic statement by itself does not specify a successful pair. Our contribution is an explicit means of choosing certified rational approximations that does not ask for this information. We claim neither priority for a convergent expression nor improved numerical estimates.

\subsection{Background and dependencies}

Loop erasure exhibits different scaling in different dimensions. In the plane Schramm \cite{schramm} proposed a description based on conformal invariance. Lawler, Schramm and Werner \cite{LSW} identified the curve limit with radial $\mathrm{SLE}_2$. In dimension four Lawler, Sun and Wu \cite{LSWu} proved convergence results for logarithmically renormalized escape probabilities. In dimension three the existence and symmetries of the scaling limit were established by Kozma \cite{kozma}. The connection between growth and avoidance used here is due to Shiraishi \cite{growth}. Li and Shiraishi \cite{natural} also proved convergence in the natural parametrization. Hern\'andez-Torres, Li and Shiraishi \cite{mink} relate the limiting occupation measure to Minkowski content and give sharp one-point estimates. Our argument uses the range without an occupation measure. For a quantitative lower bound on $\beta$ see Liu \cite[Theorem 1.1]{liu}. Simulation studies include Agrawal and Dhar \cite{AD} and Wilson \cite{wilson}. No estimate from simulation enters the proof.

The Brownian loop soup originated in the planar work of Lawler and Werner \cite{LW}. Lawler and Trujillo Ferreras \cite{LTF} studied its random walk approximation. In dimension three Sapozhnikov and Shiraishi \cite{SS} proved a decomposition of the Brownian trace and proposed uniqueness of the underlying simple path law. Cai \cite{cai} introduced a family of loop-catchers and a Green function method. Cai, Li and Shiraishi \cite{CLS} proved the three-dimensional characterization. We use the formulation and multiscale analysis in Cai, Croydon, Li and Shiraishi \cite{CCLS}, abbreviated CCLS. The characterization is essential. We give the details of the hitting argument with specified constants since a bound involving an unspecified positive power would supply no choice of parameters for our tests.

We review the exact inputs in Section~\ref{setting}. Sections~\ref{local}--\ref{hittest} establish the hitting estimate. Sections~\ref{bridges}--\ref{compact} prove Theorem~\ref{lawthm}. The rest of the argument concerns passage between scales. Sections~\ref{weights}--\ref{join} give path comparisons, Sections~\ref{tests}--\ref{lower} prove the two probability estimates, and Section~\ref{answer} assembles the series.

\section{Conventions and input theorems}\label{setting}
\sectionmark{Inputs}

\subsection{Lattice paths}

We use $B(x,r)=\{y:|x-y|<r\}$ and $B(r)=B(0,r)$, intersecting with $\Z^3$ in lattice statements. For a walk let $T_A$ be first entrance in $A$, counting time zero, and $\tau_U$ first exit from $U$. We abbreviate $\tau_{B(R)}$ to $\tau_R$. A prefix at $a$ stops with the first vertex outside $B(a)$. A suffix at $h$ starts with the last vertex in $B(h)$, included. We apply both conventions to the resulting list after erasure as well as to ordinary walks. In general erasing a walk stopped at $a$ gives a different law from taking the prefix at $a$ of a longer erasure.

For any transient path the initial finite parts of the chronological erasure stabilize. Indeed the next vertex after the initial vertex is the one following its last occurrence. Repeat on the remaining path. Every finite number of these last visits occurs in finite time. Denote infinite loop erasure from zero by $K^\infty$ and its prefix at $R$ by $K^\infty_R$. Write
\begin{align*}
 E^\infty_R &=\PP\{W_R[1,\tau_R]\cap K^\infty_R=\varnothing\},\\
 E(h,R)&=\PP\{W_R[1,\tau_R]\cap K_R^{\mathrm{suf}}(h)=\varnothing\}.
\end{align*}
Here the superscript denotes the suffix. The start of $W_R$ can be included in the second event when $h>1$, since the suffix then stays at radius at least $h-1$.

We use the following facts, in the numbering of the cited preprints.
\begin{enumerate}
\item Shiraishi \cite[Theorem 1.1.4 and Sections 6--8]{growth} proves \eqref{defbeta} and the relation $\alpha=2-\beta$ with the escape exponent. In particular $0<\alpha<1$. By Propositions 6.2.1, 6.2.2 and 6.2.4 there, together with \eqref{sharp}, for dyadic integer radii and $2\le h\le R$,
\begin{equation}\label{powers}
   E_R^\infty\asymp E_R\asymp R^{-\alpha},\qquad
   E(h,R)\asymp(h/R)^\alpha .
\end{equation}
In fact $E_R\asymp E_h E(h,R)$, and $E_R^\infty\asymp E_{4R}$. We need only the upper estimate for $E(h,R)$. Monotonicity of $E_R^\infty$ by nesting on one infinite pair of paths extends its bounds to all real $R\ge2$.
\item By the separation theorem \cite[Theorem 6.1.5 and (6.8)]{growth}, the event defining $E_R$ has a subevent of probability at least $c_0 E_R$, with $c_0>0$ independent of $R$, on which
\begin{equation}\label{sep}
 \begin{cases}
 y_1\ge 2R/3 & (y\in K_R,\ |y|\ge 3R/4),\\
 y_1\le-2R/3 & (y\in W_R,\ |y|\ge 3R/4).
 \end{cases}
\end{equation}
Reflection permits this choice of signs. The ordinary walk in the avoidance event may not revisit zero.
\end{enumerate}
The symbol $\asymp$ means comparison in both directions by positive absolute constants, and $\lesssim$ means the corresponding upper bound. No constant in \eqref{powers} or in the probability of \eqref{sep} will be needed to form a coefficient.

\subsection{The limiting ranges}

Let $W$ be the range of standard Brownian motion from zero up to and including first exit from $D$. Rescale lattice space by $R^{-1}$. Then $W_R$ converges in distribution as a compact set to $W$, by the invariance principle and immediate crossing of the sphere. To use standard Brownian motion one takes $3R^2$ steps per unit of time. In passing between lattice vertices and interpolated paths the Hausdorff error is at most $1/R$. The analogous statement for $K_R$ with limit $K$ follows from CCLS, Theorem A$'$ \cite{CCLS}. One can work in a fixed slightly larger closed ball to accommodate the last lattice step. Independent samples converge jointly. By Shiraishi \cite[Theorem 1.1.1]{dim}, $\dim_{\mathrm H}K=\beta$ almost surely.

Here is the form of CCLS, Theorem B, used below. For $F\in\cH$ adjoin the ranges of all loops of an independent Brownian loop soup in $D$ of intensity one that meet $F$ itself, and take the closure. Call the random result $\cD(F)$. We use the loop measure of CCLS (2.1), given explicitly in Section~\ref{bridges}. The law $\nu$ is the unique probability law on connected compact subsets of $\barD$ containing zero and meeting $\partial D$ in exactly one point such that
\begin{equation}\label{recovery}
                           \cD(K)\ \stackrel{\mathrm{law}}=\ W.
\end{equation}
Only direct hits count. A loop that meets another added loop but misses $F$ has no effect. This is used both in controlling small loops and in comparing different input sets. The preprint theorem includes a family of intensities, but uniqueness for intensity one suffices here.

\subsection{Which estimates must be explicit?}

All estimates for growing lattice scales with specified numerical factors hold for sufficiently large scales at \emph{fixed} indicated shape ratios. For example, a step with length a small fixed fraction of a radius still tends to infinity. We may take the radius above finitely many thresholds before passing to a limit. Uniformity over locations or directions at fixed scale will be justified separately. Our tests never use these thresholds. In contrast, the approach distance in Theorem~\ref{hit} and the comparison factor in Theorem~\ref{interval} occur in the tests themselves. To avoid implicit choices, we give elementary estimates with wide numerical margins for both.

\section{Estimates for ordinary walk}\label{local}
\sectionmark{Green functions}

\subsection{Ball estimates}

Use the Green function counting visits, including time zero, and write $G_U$ when the walk is killed at exit of $U$. With $g=3/(2\pi)$,
\begin{align}
 G(x,y)&=(g+o(1))/|x-y|,\label{green}\\
 G_U(x,y)&=G(x,y)-\E_x G(X_{\tau_U},y)\label{subtract}
\end{align}
for $|x-y|\to\infty$ in the first line and $U$ finite in the second. The asymptotic is uniform in direction \cite[Theorem 4.3.1]{LL}. The subtraction follows by the Markov property. Stopping $G(X_j,z)$ at first entrance to a ball about $z$ gives, for $|x-z|=d>a$ and fixed $a/d$,
\begin{equation}\label{return}
             \PP_x(T_{B(z,a)}<\infty)\le(1+o(1))a/d .
\end{equation}
Indeed the stopped value at entrance is at least $(g-o(1))/a$ and the free Green function is a nonnegative supermartingale. The same bound holds for $d$ larger than a prescribed multiple of $a$ by the same uniform asymptotic.

\begin{lem}\label{harnack}
If $H$ is harmonic in $B(z,t)$ with nonnegative exit data, for all sufficiently large $t$ one has
\[
                      H(x)\le 100 H(y)
                         \quad(x,y\in B(z,t/2)).
\]
\end{lem}
\begin{proof}
Translate $z$ to zero. For scaled positions $u,v$ lying in compact subsets of $D$ and separated by a positive distance, the Green function in $B(t)$ multiplied by $t$ tends to
\begin{equation}\label{ballgreen}
          g\left(\frac1{|u-v|}-
            \frac1{\sqrt{|u-v|^2+(1-|u|^2)(1-|v|^2)}}\right).
\end{equation}
This follows from \eqref{subtract}. In the subtracted term use the invariance principle for the exit location. The harmonic extension of $1/|w-v|$ from $|w|=1$ is the second reciprocal in \eqref{ballgreen}, since it is constant for $v=0$ and otherwise a multiple of the potential of the exterior point $v/|v|^2$. Convergence holds along arbitrary sequences with converging scaled positions as above, hence uniformly on these compact sets.

For $|u|=3/4$ and $|v|\le1/2$ we have $1/4\le|u-v|\le5/4$ and $(1-|u|^2)(1-|v|^2)\ge21/64$. Thus the limit is strictly between $0.032$ and $3$, using $g(4/5-8/11)>0.032$ for the lower bound. These bounds persist for the first lattice entrance into $B(3t/4)$ from outside. For each possible exit site of $B(t)$ sum the killed Green functions to its inside neighbors times $1/6$. Reverse each Green function by symmetry and stop first at entrance to $B(3t/4)$. The common probability of reaching this inner ball before being killed cancels in the comparison between poles $x,y$. This gives the factor $3/0.032<100$ for the exit probabilities and then for $H$.
\end{proof}

\subsection{Passage down a tube}

A tube about a rectifiable curve will mean the full neighborhood of the curve of a specified radius. The following estimate applies whether or not the tube overlaps itself.

\begin{lem}\label{tube}
Let $U$ contain the lattice sites of a tube of radius $10^{-16}l$ about a curve from $x$ to $y$ of length at most $10^4l$. For lattice endpoints,
\[
                      G_U(x,y)\ge 2^{-10^{30}}/l .
\]
The probability of traversing the tube up to a ball of radius $10^{-19}l/4$ at its last center before leaving $U$ is at least $2^{-10^{30}}$. With any fixed positive relative radius and bounded relative length the corresponding two bounds hold with positive constants depending only on these parameters, with a sufficiently small fixed relative target radius.
\end{lem}
\begin{proof}
Choose centers along the curve at arc length spacings at most $a=10^{-19}l$, rounding to lattice points with bounded error. From within $a/4$ of one center the start is within $1.3a$ of the next. Stop the Green function with pole at that next center upon entering its $a/4$-ball or exiting its $10a$-ball. If initially outside the smaller ball, the initial value is at least $g/(1.4a)$, the value at the inner hit is at most $5g/a$, and at the outer exit at most $g/(9a)$, by \eqref{green}. Harmonicity gives an inner hit probability at least $1/100$. The entire larger ball is in the tube. At the last center the killed Green function from this near is at least $1/(10a)$ by \eqref{subtract}. This holds also for distances $o(a)$ by \eqref{green} and positivity at bounded distances. At most $2\cdot10^{23}$ applications of the Markov property suffice. Their product gives both estimates. Decreasing the spacing to accommodate another fixed relative radius gives the last assertion.
\end{proof}

\subsection{Escaping an obstacle near a spherical cut}

Paths conditioned to avoid a set of sites may have to start just one step from that set. A lower bound on the unconditioned probability of leaving a small neighborhood in a prescribed direction would be inadequate here. The following estimate compares that probability to survival in the same neighborhood.

\begin{lem}\label{direction}
Let $e$ be a unit vector, $s>0$, $a\le s/1000$, with $a$ sufficiently large. Suppose a set $F$ satisfies
\begin{equation}\label{obstacle}
      e\cdot u\le |u|^2/(2s)
                   \quad(x+u\in F,\ |u|\le 2a).
\end{equation}
From $x$ let $\tau$ denote first exit from $B(x,a)$. Write $A$ for avoidance of $F$ at times $1,\ldots,\tau$. Then
\[
        \PP_x(A,\ e\cdot(X_\tau-x)\ge a/100)
                              \ge \PP_x(A)/100 .
\]
\end{lem}
\begin{proof}
The polynomial
\[
                 H(u)=e\cdot u+\frac{3(e\cdot u)^2-|u|^2}{16a}
\]
is lattice harmonic, by averaging squared increments over the six neighbors. For fixed $w=|u|\le 2a$ it increases with the projection $e\cdot u$ on $[-w,w]$. At the upper bound in \eqref{obstacle} its value is nonpositive. At exits with projection below $a/100$, using $a\le w\le a+1$, it is at most $-a/30$. On the other exits it is at most $2a$. Stop at exit or the first positive-time hit of $F$, assigning simultaneous occurrences to the hit. Since $H(0)=0$, optional stopping gives the assertion, even with a forbidden return to $x$.
\end{proof}

For an outward step at $x$ with $F$ inside the sphere through $x$, the supporting plane gives \eqref{obstacle}. For an inward step with $F$ outside that sphere, take $e=-x/|x|$ and $s=|x|$ in coordinates about its center. Expanding $|x+u|^2$ proves \eqref{obstacle}. In this case a favorable exit lowers the radius by at least $a/200$ for large $a$, because the quadratic correction is bounded by $(a+1)^2/|x|$. An outward exit increases the radius by at least $a/100$.

\section{Capacity that survives loop erasure}\label{capacity}
\sectionmark{Persistent capacity}

Here we begin the proof of the hitting estimate. A long loop-erased path crosses many annuli centered at a nearby point. An ordinary walk can meet it with a definite probability on each annulus where its capacity is large. The difficulty is that a large piece present at one time might be erased later. We first isolate a smaller piece that is guaranteed to remain. This is the method of CCLS, Lemma 5.4, using the exchange argument of Lyons, Peres and Schramm \cite[Lemma 4.1]{LPS}.

\subsection{Capacity convention}

For a finite set $F$ define
\[
       e_F(v)=\ind_{\{v\in F\}}\PP_v\{X_j\notin F\text{ for }j\ge1\},
       \qquad \wcap(F)=\sum_{v\in F}e_F(v).
\]
Then
\begin{equation}\label{last}
          \PP_x(T_F<\infty)=\sum_{v\in F}G(x,v)e_F(v),
\end{equation}
by partition according to the time and site of the last visit. With killing on exiting $U\supset F$, replace $G$ by $G_U$ and require no positive return before killing, which can only increase each charge. We use the free capacity throughout.

For a list of distinct sites we call the initial part ending at a specified entry its prefix through that entry. When processing new vertices by chronological erasure, a prefix through entry $j$ survives if no later vertex equals an entry strictly before $j$. Returns to entry $j$ itself merely delete later entries. This observation holds even for an initial list whose consecutive vertices are not neighbors.

\begin{lem}\label{persist}
Put $q=2^{-200}$. Let $U$ be a finite set containing $B(a,4L)$, where $L$ is sufficiently large. Start with any list of distinct vertices in $B(a,L/64)$ ending at $a$. Continue with a walk $X$ from $a$ until $T=\tau_U$. At $\sigma=\tau_{B(a,L/2)}$ let the current erasure be $\lambda$. Let $J$ be the prefix of $\lambda$ through the earliest entry of $\lambda$ visited by $X[\sigma,T]$. Then $J$ lies in $B(a,L/2+2)$, persists as a prefix from time $\sigma$ to time $T$, and
\begin{equation}\label{persistence}
                        \PP(\wcap(J)\ge qL)\ge q .
\end{equation}
\end{lem}

\begin{proof}
The tip $X_\sigma$ is among the visited entries. The assertions about location and persistence follow immediately from the construction. To estimate capacity take an independent walk $Y$ from $y$ with $3L/4\le|y-a|\le L$, continued until it exits $U$. Let $\tau'$ be its first exit from $B(a,2L)$. Count meetings with multiplicity,
\[
                Z=\sum_{i<\sigma,\ j<\tau'}\ind_{\{X_i=Y_j\}} .
\]
At any $v\in B(a,L/32)$ the killed Green functions of $X$ and $Y$ up to these respective stops are both at least $1/(10L)$. For the second use $|y-v|\le33L/32$ and distance at least $63L/32$ at exit in \eqref{subtract}. For the first use distances $L/32$ and $15L/32$ as upper and lower bounds, respectively. Bounded distances are covered by positivity as before. Counting points just in an inscribed cube therefore gives
\begin{equation}\label{Z1}
                         \E Z\ge 2^{-26}L .
\end{equation}

For a walk from $x$ write $N(u)$ for the number of visits to $u$ before the relevant stop. Ordering the two visits gives
\[
       \E_x[N(u)N(v)]\le G(u,v)\big(G(x,u)+G(x,v)\big)
\]
by symmetry of $G$. This upper bound also permits $u=v$. Uniformly in $x\in B(a,2L)$,
\[
               \sum_{v\in B(a,2L)}G(x,v)^2\le 10^4L .
\]
Indeed group sites at distance between $j$ and $j+1$ and bound their number by the volume of the spherical shell enlarged by one on each side, using disjoint unit cubes. For large $j$ this is at most $100j^2$ and $G(x,v)\le1/j$. The finitely many smaller shells have bounded contribution. By independence and
\[
       (a_u+a_v)(b_u+b_v)\le a_u^2+a_v^2+b_u^2+b_v^2
\]
we find
\begin{equation}\label{Z2}
 \E Z^2\le\sum_{u,v\in B(a,2L)}G(u,v)^2
        \sum_{w=u,v}\big(G(a,w)^2+G(y,w)^2\big)
                       \le4(10^4L)^2 ,
\end{equation}
where the inner sum counts both terms even for equal indices.

Fix deterministic $i,j$ and condition on the two histories through those times on the event that this pair is counted. The two remaining walks up to exit from $U$ are exchangeable. In the current erasure at $i$, let $j_X,j_Y$ be the least indices visited by these two futures, counting their common start. The prefix through $j_X$ persists up to $T$. In particular it is a prefix at $\sigma$, and $X[\sigma,T]$ cannot hit a strictly earlier entry. Thus this prefix is in $J$. On $\{j_Y\le j_X\}$ the walk $Y$ hits $J$, and this conditional event has probability at least $1/2$.

For $E=\{Y\text{ hits }J\text{ before leaving }U\}$, summing over the deterministic pairs gives $\E[Z\ind_E]\ge \E Z/2$. It is important that the meeting times were fixed before conditioning. By Cauchy--Schwarz, \eqref{Z1} and \eqref{Z2},
\[
          \PP(E)\ge\frac{(\E Z)^2}{4\E Z^2}>2^{-90}.
\]
Conditionally on $X$, \eqref{last} bounds this probability by $10\wcap(J)/L$, since $y$ is at distance at least $L/4-2$ from $J$. Hence
$\PP(\wcap(J)\ge qL)\ge 2^{-90}-10q>q$.
\end{proof}

\section{One visit to an annulus}\label{visits}
\sectionmark{One visit}

Fix a lattice center $z$ and a large radius $r$. Define
\begin{align*}
 A_1 &=\{y:r\le|y-z|<2r\},\\
 \Omega&=\{y:r/2\le|y-z|<4r\},\\
 A_2 &=\{y:r/3\le|y-z|\le5r\}.
\end{align*}
For $F\subset A_2$ put $u(F)=\PP_z(T_F<\tau_{B(z,8r)})$. By \eqref{last}, \eqref{green} and \eqref{subtract},
\begin{align}
              u(F)&\ge \wcap(F)/(100r),\label{uf}\\
     \PP_x(T_F<\infty)&\le100r\,u(F)/b
                              \quad(\dist(x,F)\ge b).\label{missf}
\end{align}
Indeed $g(1/5-1/8)>1/100$ gives the killed lower bound at $z$. For the upper bound use $G(x,v)\le1/b$ for $b$ large, then \eqref{uf}. We will take $b/r$ to be a small fixed constant.

A visit begins with a site in $A_1$ and continues to the first exit from $\Omega$, including the exit point. Start the visit with the current list restricted to $A_2$, retaining the original order. Updating this restricted list agrees with restricting the updated full list, since every new site through the exit is in $A_2$. Indeed a return to a retained site deletes exactly the retained sites after it. A new site in $A_2$ is new in both lists. Write $\xi_t$ for this restricted erasure, with time zero the visit entrance and $T$ the exit time.

\begin{lem}[Crossing estimate]\label{cross}
Let $f(y)=|y-z|$ or $f(y)=-|y-z|$. Let $s$ and $s+\theta r$ be in the interval of values of $f$ between radii $r$ and $2r$, with $0<\theta<1/10$. Given $0<p<1/10$, take the first integer $m\ge3$ such that $(1-q/200)^m<p$, with $q$ as in Lemma~\ref{persist}. Set
\begin{equation}\label{levpar}
  \Delta=\frac{\theta r}{m+2},\qquad
  L=\frac{\Delta}{1000},\qquad a=\frac{L}{1000},\qquad
  \delta=\frac{q a}{10^8 r}.
\end{equation}
Given any entrance history, the following joint event has probability at most $p$ for all sufficiently large $r$.
\begin{enumerate}
\item At some time of the visit all of $\xi_t$ is in $\{f\le s+1\}$.
\item The end list $\xi_T$ reaches $\{f\ge s+\theta r\}$.
\item Its prefix $P$ through the first such reach has $u(P)<\delta$.
\end{enumerate}
The threshold on $r$ may depend on $\theta,p$.
\end{lem}

\begin{proof}
We detail the last-creation argument of CCLS, Proposition 5.6 and (5.55). Let $\vartheta$ be the first time in the first condition, infinite if it fails. For $1\le i\le m+1$ use levels $s_i=s+i\Delta$. Let $E_i$ require $\vartheta\le T$, that the end list crosses strictly above $s_i$, and that its prefix through the first such crossing has $u<\delta$. The events decrease with $i$ by monotonicity of $u$, and the event to be bounded is contained in $E_{m+1}$.

Fix $i\le m$. Partition $E_i$ according to the prefix $(F,v)$, with $F$ a list in $\{f\le s_i\}$ and $f(v)>s_i$, and according to the last time $t$ when that prefix was absent. In this notation $u(F,v)<\delta$, and we use $F$ also for the set of entries. The first entry of the restricted list is permanent and lies below the level on $\{\vartheta\le T\}$, so $F$ is nonempty. The partition events take the precise form
\begin{equation}\label{creation}
 \{\vartheta\le t<T,\ \xi_t=F,\ X_{t+1}=v,\
                                  X[t+1,T]\cap F=\varnothing\}.
\end{equation}
In fact at time $\vartheta$ this prefix is absent since $\Delta>1$. It cannot first appear by truncation, which preserves only prefixes already present. It must be formed by appending $v$. A later visit to $F$ would delete $v$ and contradict the choice of $t$. Conversely the displayed conditions ensure persistence of this prefix. This also shows that $v$ is a neighbor of the tip of $F$, despite possible jumps inside the restricted list.

Condition on a positive probability event \eqref{creation}. The future from $v$ has the law of walk conditioned only to avoid $F$ through exit from $\Omega$, by the Markov property at the fixed time $t+1$. Since $s_i<f(v)\le s_i+1$, the ball $B(v,a)$ is well inside $\Omega$. Let $A$ be avoidance of $F$ up to and including exit from this small ball. On a subset of $A$ of probability at least $\PP_v(A)/100$, the exit point $x$ has
\[
                   f(x)>s_i+a/200 .
\]
For the plus sign use the supporting plane in Lemma~\ref{direction}, and for the minus sign its inward sphere estimate. Thus $\dist(x,F)\ge a/200$ and the unconditioned probability from $x$ of ever hitting $F$ is at most
\[
                   20000r\delta/a <q/2
\]
by \eqref{missf}.

The part of the list from $v$ onward at this small exit lies in $B(x,L/64)$, since $2(a+1)<L/64$. Ignore $F$ temporarily. Apply Lemma~\ref{persist} from $x$ with this part as prior list and region $\Omega\supset B(x,4L)$. With probability at least $q/2$ the continuation both avoids $F$ and gives a persistent piece $J$ with capacity at least $qL$. On avoidance the ignored part $F$ simply remains in front. At the time the piece is selected the list has not crossed $s_{i+1}$ since $1+2a+L<\Delta$. The retained prefix therefore precedes any first crossing of $s_{i+1}$ in the final list. By \eqref{uf} it contributes $u(J)\ge qL/(100r)>\delta$.

Under the unconditioned law the favorable probability is at least $\PP_v(A)q/200$ and includes avoidance for the entire visit. Conditioning on that avoidance divides by a probability at most $\PP_v(A)$. Consequently each event \eqref{creation} excludes $E_{i+1}$ with conditional probability at least $q/200$. Sum the disjoint alternatives and iterate to obtain
\[
                   \PP(E_{m+1})\le (1-q/200)^m<p .
\]
All level gaps tend to infinity at fixed $\theta,p$, so the unit overshoots above are harmless.
\end{proof}

\section{An explicit approach distance}\label{hittest}
\sectionmark{Hitting estimate}

For a mesh point $y\in N^{-1}\Z^3$ write $\PP_y^{[N]}$ for the law of an independent walk on this mesh, without killing at the unit sphere. Hitting includes time zero.

\begin{thm}\label{hit}
Given rational $0<d<1/10$ and $0<\eps<1$, the prescription below produces rational $0<\rho=\rho(d,\eps)<d/100$ with the following property. For all sufficiently large integers $N$, outside an event of $K_N$-probability at most $\eps$,
\begin{equation}\label{hiteq}
   \sup_{y:\dist(y,K_N/N)\le\rho}
       \PP_y^{[N]}\big(T_{K_N/N}>\tau_{B(y,d)}\big)\le\eps .
\end{equation}
\end{thm}

This is a version of the Beurling-type estimate of Sapozhnikov and Shiraishi \cite[Section 3]{SS} with explicit choices at fixed macroscopic ratios. Our organization follows CCLS, Lemmas 5.8--5.9 and Theorem 5.10. The number of scales will be chosen before $N$ grows.

\subsection{Counting visits}

In unscaled units take $I\ge12$ even, $s_0>0$ large and $r_i=64^i s_0$, $1\le i\le I$. Around a lattice point $z$ form the annuli $A_{1,i},\Omega_i,A_{2,i}$ of Section~\ref{visits}. The $A_{2,i}$ are disjoint. Use the entire infinite walk underlying the stopped path. Count a visit whenever it enters any $A_{1,i}$, waiting until exit from $\Omega_i$ before looking again. Write $V$ for the total number of visits.

\begin{lem}\label{count}
For $m\ge1$ and all sufficiently large $s_0$,
\[
             \PP(V\ge m)\le 4\cdot64^{I/2}(99/100)^{m-1}.
\]
\end{lem}
\begin{proof}
Let $Y_t=G(X_t,z)$, setting $Y_\infty=0$. At an entrance the value is positive. From that entrance to its exit the ratio $D'$ of final to initial value lies outside $(2/3,3/2)$ by \eqref{green}, since the exit distance is at least twice the entrance distance or at most half of it. For such a ratio
\[
            \sqrt{D'}\le\frac{99}{100}\frac{1+D'}2,
       \qquad \frac{2\sqrt{2/3}}{1+2/3}=\frac{2\sqrt6}5<\frac{99}{100}.
\]
Conditionally on the entrance history, $\E D'\le1$ by optional stopping. Thus the expected square root contracts by $99/100$ across a visit. Between visits it does not increase, by concavity and the supermartingale property, with zero at infinity justified by Fatou's lemma. At all entrances the square root lies between $\sqrt{g/(3r_I)}$ and $\sqrt{2g/r_1}$. Comparing the expected value at the $m$th entrance to that at the first gives the bound.
\end{proof}

\subsection{A surviving crossing}

Set
\begin{equation}\label{vispar}
      \lambda=10^5,\qquad M=24\lambda,\qquad
      \theta=(M+2)^{-1},\qquad p=2^{-100\lambda},
\end{equation}
and take $\delta$ from \eqref{levpar}, which is independent of $r$. Disregard the scale, if any, with the initial point in $\Omega_i$. On each other scale $r=r_i$ choose the sign of $f$ so that the initial point is on the low side of the annulus. Put
\[
 h_j=h_0+j\theta r\quad(0\le j\le M),\qquad
 h_0=\begin{cases}r &\text{for the plus sign},\\-2r&\text{for the minus sign}.\end{cases}
\]
On the $j$th visit to this scale, for $1\le j\le M$, test the event of Lemma~\ref{cross} with $s=h_{j-1}$. Call occurrence of this event a failure. All other visits are counted but untested.

Order visits over all scales. At each entrance the scale and local visit number are known, and the failure probability conditional on the past is at most $p$. A failure is determined by the corresponding exit. Thus a specified set of $a$ visits all fail with probability at most $p^a$, by induction with absent visits counting as no failure. By Lemma~\ref{count} and a union bound, the probability of $V>\lambda I$ or of at least $I/12$ failures in the first $\lambda I$ visits is at most
\begin{equation}\label{visiterror}
    4\cdot64^{I/2}(99/100)^{\lambda I-1}
                             +2^{\lambda I}p^{I/12}\le 2^{-100I}.
\end{equation}
For the last inequality use $(99/100)^{100}<1/2$.

Off this exceptional event consider any finite stopping time of the path, and its final erasure $L_*$, provided it meets $B(z,s_0)$ and is not contained in $B(z,8r_I)$. Discard scales with more than $M$ visits, with a failure, or with either endpoint in $\Omega_i$. The discarded number is at most $I/24+I/12+2$, leaving at least $I/2$ scales.

At each remaining scale take in $L_*$ the first vertex strictly beyond each level $h_0,\ldots,h_M$. All exist by the crossing assumption and initial sign. They are in $A_1$ and are distinct and ordered, by unit steps and $h_M=h_0+r-2\theta r$. Their last visit times in the original stopped walk are strictly increasing. Indeed the last-visit description in Section~\ref{setting} applies to any finite path, and at such a last time the current erasure is exactly the final prefix through that vertex. The latter prefix persists to the stopping time.

Let $b_0,\ldots,b_M$ be the local visit numbers of those times. They lie in $[1,M]$ in nondecreasing order. Choose the least $j$ with $b_j\le j$. Then $j\ge1$ and
\[
                      j\le b_{j-1}\le b_j\le j .
\]
Thus both corresponding times occur within visit $j$. This visit ends by the stopping time, since the endpoint is outside $\Omega_i$. At the earlier time all vertices of the erasure have $f\le h_{j-1}+1$. At the later time a prefix reaching beyond $h_j$ persists to the end of the visit. Restriction to $A_2$ preserves these properties. In particular the prefix tested by Lemma~\ref{cross} is contained in $L_*\cap A_2$. The absence of a failure implies
\[
                           u(L_*\cap A_2)\ge\delta .
\]
This argument uses no choice of the visit based on future information in the probability bound \eqref{visiterror}. All the candidate visits were tested.

\subsection{Choice of the distance}

\begin{proof}[Proof of Theorem~\ref{hit}]
At a retained scale the probability of hitting $L_*\cap A_2$ before leaving $B(z,8r_i)$ is harmonic on $B(z,r_i/3)$. By Lemma~\ref{harnack} it is at least $\delta/100$ throughout $B(z,r_i/6)$. An exit from $B(z,8r_i)$ is inside $B(z,r_{i+1}/6)$ for large $s_0$. Applying the Markov property successively, a test walk from anywhere in $B(z,s_0)$ misses the path through its last exit test with probability at most $(1-\delta/100)^{I/2}$.

Set $s_0=dN/(100\cdot64^I)$. Take the first even $I\ge12$ with
\begin{equation}\label{grid}
      (100N/s_0)^3 2^{-100I}<\eps,\qquad
                         (1-\delta/100)^{I/2}<\eps .
\end{equation}
These are rational tests independent of $N$, and both left sides tend to zero. Define
\begin{equation}\label{rho}
                   \rho=\frac{s_0}{10N}=\frac{d}{1000\cdot64^I}.
\end{equation}
For large $N$ a cubical grid of lattice centers with spacing $\lfloor s_0/4\rfloor$ covers $B(2N)$ within $s_0/3$ with at most $(100N/s_0)^3$ points. The first inequality in \eqref{grid} makes the previous conclusion simultaneous for these centers except on a set of probability less than $\eps$.

For a relevant $y$ choose a center $z$ near $Ny$. Then $K_N$ meets $B(z,s_0)$ and must leave $B(z,8r_I)$ since its endpoints are at least $N$ apart. The last test ball is strictly inside $B(Ny,dN)$ with room for a unit overshoot. Apply the second inequality of \eqref{grid} and rescale. Since the resulting bound depends on the final path alone, the exceptional probability is a bound for its marginal law.
\end{proof}

\section{From close approaches to continuous tests}\label{bridges}
\sectionmark{Brownian loops}

A pair of disjoint compact sets has positive distance, but weak convergence does not give a uniform bound on the probability that this distance is small. We first derive such a bound for independent Brownian paths and $K$, with a parameter choice suited to integration over a loop soup.

\begin{lem}\label{approach}
Fix $d,\eps,\rho$ as in Theorem~\ref{hit}. Let $B$ be free standard Brownian motion from any fixed point of $\R^3$, independent of $K$. On any deterministic finite interval $[0,T]$ the event
\[
 \left\{\begin{array}{l}
 B[0,T]\cap K=\varnothing,\quad \text{and for some }0\le u<v\le T,\\
 \dist(B_u,K)<3\rho/4,\qquad |B_v-B_u|>2d
 \end{array}\right\}
\]
has probability at most $2\eps$.
\end{lem}
\begin{proof}
In the independent walk approximation take the first mesh time at distance at most $\rho$ from $K_N/N$. Condition on the latter set and use the strong Markov property. Except for the exceptional sets in Theorem~\ref{hit}, the chance of missing it up to displacement $d$ after that time is at most $\eps$. The exceptional probability adds at most $\eps$.

To transfer this bound observe that the displayed event is open in the uniform path and Hausdorff set topologies. On this event the minimum distance over $[0,T]$ is positive. In any converging approximation, for large $N$ there are mesh times close to $u,v$ with the first position within $\rho$ and mutual distance greater than $2d$. At least one is farther than $d$ from the first mesh approach, which occurred no later than the former time. No mesh hit has occurred through these times. For instance, take an almost surely converging representation of the joint weak convergence on these separable complete metric spaces and apply Fatou's lemma to these indicators. This gives the stated inequality, without assuming continuity of the intersection event.
\end{proof}

\subsection{Loop normalization}

For $t>0$, $x\in\R^3$, write $\mathsf P_{x,x}^t$ for the free Brownian bridge probability with common endpoint $x$ and duration $t$. The intensity measure for the loop soup in \eqref{recovery}, evaluated on events of loop ranges, is
\begin{equation}\label{soup}
  \mu_D(\mathcal A)=\int_D\int_0^\infty
       \mathsf P_{x,x}^t(\ell\subset D,\ \ell\in\mathcal A)
                           \frac{\dd t\,\dd x}{(2\pi t)^{3/2}t}.
\end{equation}
Here $\ell$ denotes both the bridge and its range. This is CCLS (2.1) since the killed transition density times the killed bridge law is the free density times the bridge law restricted to survival. We use rooted bridges in the integral. There is no extra quotient factor for a change of root. See also \cite{LW,LTF,SS}. A unit intensity soup is a Poisson random measure with mean $\mu_D$.

\begin{lem}\label{nearloop}
For $0<a<1<A$ the expectation over $K$ of the measure of loops of duration in $[a,A]$ which miss $K$ but have distance at most $\rho/2$ from it is bounded above by
\begin{equation}\label{nearcost}
                   1000a^{-2}\big(\eps+100d^3 a^{-3/2}\big).
\end{equation}
\end{lem}
\begin{proof}
For fixed root and time use reversal of the bridge to restrict the approach to its first half at cost two. Drop the domain restriction for an upper bound. Through time $3t/4$ the bridge law relative to free motion has density at most $8$, by the ratio of the heat kernels at times $t/4$ and $t$. Use only the miss through $3t/4$.

For free motion let $\sigma$ be first entry to the closed $\rho/2$-neighborhood of $K$. On $\{\sigma\le t/2\}$ either the displacement from $B_\sigma$ exceeds $2d$ by $3t/4$, or $B_{\sigma+t/4}$ lies within $2d$ of $B_\sigma$. With the miss restriction the first alternative has probability at most $2\eps$ by Lemma~\ref{approach}. The second has probability at most $100 d^3 t^{-3/2}$ by the strong Markov property with $K$ revealed and the maximum Gaussian density. Thus the integrand probability before restriction to $D$ is bounded by $16(2\eps+100d^3t^{-3/2})$. Integrating \eqref{soup} and using $a<1$ proves \eqref{nearcost}.
\end{proof}

\subsection{A continuous approximation to adjoining loops}

For $0<\eta<1$ rational make the following choices, using successive powers of two and their reciprocals. The mass of durations above $A$ is at most $10A^{-3/2}$. At the other end,
\begin{equation}\label{tiny}
  \mu_D\{\text{duration}<a,\ \diam(\ell)>\eta\}
       \le 1000\int_0^a t^{-5/2}\exp(-\eta^2/(100t))\dd t.
\end{equation}
Indeed a free bridge can be written $x+B_s-(s/t)B_t$ for Brownian motion from zero. Its diameter is at most $4\sup_{s\le t}|B_s|$. Coordinate reflection and the Gaussian tail bound give $12\exp(-\eta^2/(96t))$ for the event of larger diameter. Integration gives \eqref{tiny}. In particular the number of soup loops above any fixed diameter is finite almost surely.

Choose $A$ large and $a$ small so both omitted masses just bounded are less than $\eta$. One may require $A>1/\eta$, $a<\eta$, and replace the exponential in \eqref{tiny} using $e^{-x}\le 6/x^3$. Choose dyadic $d,\eps$ in the ranges of Theorem~\ref{hit} with $d<\eta$ making \eqref{nearcost} less than $\eta$. For definiteness decrease $d=\eps$ through inverse powers of two. All comparisons of the resulting bounds can be done by rational arithmetic and squaring nonnegative quantities. Let $\rho=\rho(d,\eps)$.

For input $F\in\cH$ restrict the soup to durations in $[a,A]$ and retain each loop independently with probability
\begin{equation}\label{thin}
                    \big(1-2\dist(\ell,F)/\rho\big)_+ .
\end{equation}
Adjoin these loops to $F$, obtaining $\cD_\eta(F)$, and put $T_\eta f(F)=\E f(\cD_\eta(F))$. Denote by $Tf(F)$ the analogous expectation for exact decoration.

\begin{prop}\label{soft}
For $0\le f\le1$ with $\Lip f\le1$ one has
\begin{align}
 \left|\int T_\eta f\dd\nu-\E f(W)\right|&\le 4\eta,\label{constraint}\\
             \Lip(T_\eta f)&\le 1+20a^{-2}/\rho.\label{Lip}
\end{align}
For every $F\in\cH$, $T_\eta f(F)\to Tf(F)$ as $\eta\downarrow0$.
\end{prop}
\begin{proof}
Couple the procedures by common loops, with one uniform mark per loop. Under $\nu$ the probability of any extra nonhitting retained loop is at most $\eta$ by Lemma~\ref{nearloop}. The probability of omitting a long loop or a short loop of diameter above $\eta$ is at most $2\eta$. On the complement every omitted attached loop is within $\eta$ of $K$, so the Hausdorff discrepancy is at most $\eta$. Use \eqref{recovery} and the two bounds on $f$.

For different inputs a particular retention probability changes by at most $2\Dist(F,F')/\rho$. The expected number of candidate loops is at most $10a^{-2}$. When the retained lists agree the output distance is at most $\Dist(F,F')$, proving \eqref{Lip}.

Finally fix $F$. For any positive diameter cutoff the finitely many larger loops eventually have their correct decisions, since each nonhitting one has positive distance and $\rho\to0$. A retained smaller loop stays within the cutoff plus $\rho$ of $F$. The same assertion without $\rho$ holds for exact hits. Take the cutoff to zero along a countable sequence. This proves almost sure Hausdorff convergence under a common soup and gives the assertion by bounded convergence.
\end{proof}

The last conclusion is only pointwise. A uniform approximation for all possible input laws is unnecessary. The explicit error in \eqref{constraint} is required for the true law, while pointwise convergence suffices to exclude any other fixed law.

\section{Finite enclosures for Brownian integrals}\label{finite}
\sectionmark{Finite enclosures}

By effective evaluation of a real quantity we mean a rule producing rational lower and upper bounds of gap less than any given positive rational. The rule must terminate for every such request. No bound on its running time is part of the definition. The next lemma treats the Brownian integrals in \eqref{constraint}. In the computability literature a distinction is made between evaluating the law of a process and realizing a random variable by access to random bits, see for instance \cite{HR,FL}. Here we need deterministic enclosures for integrals.

\begin{lem}\label{evaluate}
Suppose $f$ has known rational bounds on its absolute value and Lipschitz constant, and effective evaluation on finite rational sets. The following quantities have effective evaluations, uniform in the indicated data.
\begin{enumerate}
\item $\E f(W^{(v)})$, where $W^{(v)}$ is the Brownian range from zero through first exit from $B(v)$, $0<v\le1$ rational.
\item $T_\eta f(F)$ at a finite rational $F\in\cH$.
\end{enumerate}
The assertions also hold with a fixed finite number of independent stopped ranges and with additional finite rational set arguments, using the maximum of the component distances.
\end{lem}

\begin{proof}
By translation and scaling we may take $0\le f\le1$. We first describe enclosures at fixed truncations. We then show why successive refinements suffice even for the decisions whose stability has no prescribed quantitative rate.

\subsection*{Polygonal enclosures}

Fix a finite time horizon $T$ and divide it into $n$ equal intervals of length $h=T/n$. Let $P$ be the linear interpolation of a Brownian motion at the division times. For $u>0$,
\begin{equation}\label{polyerr}
      \PP(\|B-P\|_\infty>u)
                     \le 12 n\exp(-u^2/(24h)).
\end{equation}
On each interval the error is at most twice the largest displacement from its left endpoint. In at least one coordinate a displacement greater than $u/2$ requires an absolute increment greater than $u/(2\sqrt3)$. Reflection on the two sides and a union bound give \eqref{polyerr}. For bridges subtract the same linear endpoint term from path and polygon. For random durations use unit-time bridges scaled in space by $\sqrt{t}$, multiplying the error allowance by at most $\sqrt A$ for $t\le A$.

Take $u$ decreasing dyadically to zero and $n$ large enough that the right side of \eqref{polyerr} is below $u$ per path. The Gaussian increments are independent. Truncate each coordinate to a box using Gaussian tails with total omitted probability at most $u$. Subdivide the boxes so every resulting polygon is within $u$ of its representative. For example before bridge scaling, coordinate widths less than $u/(10n)$ suffice, even after the linear endpoint correction. Refine the duration and root intervals as well, using the bounded path coordinates on the truncated boxes to control the change caused by the scale factor. This permits any requested additional error. The probability of each box admits rational enclosures by subdivision of integrals of explicit densities. Polynomial bounds with a remainder for the exponential on compact intervals suffice. Square roots are enclosed by bisection and $\pi$ by the arctangent series. For many boxes choose the error per mass less than $u$ divided by their finite number.

On the complement of the exceptional sets we thus have uniform tubes of prescribed radii tending to zero about polygons. Adding the total exceptional probability to the upper integral and subtracting it from the lower integral allows use of the original box probabilities. In particular there is no assumption of independence between membership of a box and the quality of its path approximation.

\subsection*{Stopping at a sphere}

Take $T$ large enough that $10T^{-3/2}$ is below a prescribed error budget. This bounds the chance of not yet exiting by the probability of $B_T\in\barD$, using the Gaussian density. One may replace the stopping time by its minimum with $T$. Given a representative polygon and a uniform tube radius $w$, bracket this capped exit by the first times the polygon reaches radii $v-w$ and $v+w$, respectively, taking $T$ for a missing crossing. Assume $0<w<v$. The portion between these brackets contributes an uncertainty in the range bounded by its diameter plus the path error. Indeed the path up to the earlier time is within $w$ of that polygonal prefix, and all extra points are within that bound plus the diameter from its end. Time brackets may equally be rounded outwards with arbitrarily small additional spatial error.

Almost surely the two bracket times tend to the same capped time. Before any compactly earlier time there is a strictly positive gap to the sphere. If the actual exit is before $T$, the projection onto the outward normal at exit immediately takes positive increments by the strong Markov property and one-dimensional reflection. There are therefore positions strictly outside arbitrarily soon after exit. Uniform convergence gives the assertion, and continuity makes the extra diameter tend to zero. These conclusions apply also when $v=1$. Output comparisons can use rational finite nets of the polygonal prefix, projecting excursions outside $\barD$ back to it. Nearest-point projection is nonexpansive, and projected points can be approximated by rational points from inside the ball.

\subsection*{Loop integrals}

For a finite soup before filtering use potential roots uniformly in $[-1,1]^3$ and durations in $[a,A]$ with density proportional to $t^{-5/2}$. The number is Poisson with mean
\[
                   8(2\pi)^{-3/2}\int_a^A t^{-5/2}\dd t .
\]
Truncate the count by Markov's inequality at any required tail budget. Given the count, use independent roots, times, unit bridges and uniform marks as above. Discard a candidate unless the whole bridge lies in $D$. Use the mark to test \eqref{thin}. The mean, Poisson probabilities, interval masses and all needed weights have rational enclosures.

On a box with tubes, keep a decision only when every path and mark in the enclosure gives the same answer. The range distance to $F$ and maximum radius have uncertainty at most the tube radius at fixed representative, plus arbitrarily small rounding errors. If any needed comparison is ambiguous, allow $[0,1]$ for the entire test. Otherwise approximate the finite union by a finite rational set as above and use the Lipschitz error. These operations are finite. For example extrema on fixed polygons can be enclosed by subdividing segments into pieces of bounded diameter and using the endpoints.

There is almost surely no ambiguity in the limit at fixed count. The event of maximum radius exactly one has probability zero. Roots on the sphere have zero volume, roots outside it already determine failure, and for a root inside, a touch before the terminal time is followed immediately by a crossing. The last assertion follows by absolute continuity of the free bridge through every strictly earlier deterministic time and a countable exhaustion of the time interval. Also a uniform mark has zero probability of equaling its threshold conditionally on the bridge.

\subsection*{Termination}

First fix the horizon or count cutoff using less than a quarter of the requested accuracy for both sides of the tail error together. At these fixed truncations refine with $u=2^{-j}$. Couple the approximations to the actual paths by their increments. The summed probabilities of tube failure and box truncation over $j$ are finite for any fixed finite number of paths, so the enclosures are eventually valid almost surely. The preceding continuity and null-event arguments then give almost sure convergence to zero of the widths on the retained boxes. Widths are bounded by one and exceptional probabilities and mass enclosure errors tend to zero. By bounded convergence the integrated widths, apart from the reserved tail allowance, tend to zero. Stop when the rational bounds have the requested gap. This also proves the assertion for finite products.
\end{proof}

This proof does not require a general decision procedure for inequalities between Brownian probabilities. Only the final inequality for the width of an enclosure is tested, using rational arithmetic. Ambiguity in individual stopping, intersection or thinning decisions can persist on some boxes at every stage.

\section{Reconstructing the law by closed constraints}\label{compact}
\sectionmark{Uniqueness and approximation}

We use a compactness principle familiar in computable analysis. Probability measures on a computable metric space can be treated through integrals of tests \cite{HR}. A singleton obtained effectively as a closed subset of a recursively compact space is computable, see \cite[Section 2.6]{GHR}. We give a finite-dimensional proof with an explicit stopping condition. It matters that the constraints are imposed on laws on the \emph{entire} compact space $\cH$. The single-exit condition appearing in the uniqueness theorem is not closed in that space.

\subsection{A countable system of inequalities}

Finite rational sets form a countable dense subset of $\cH$. For convenience, a rational net in $\barD$ of any requested radius $v$ can be obtained by rounding each coordinate towards zero on a grid of spacing less than $v/2$. All its nonempty subsets give a $v$-net of $\cH$. Completeness of $\cH$ follows, for instance, by taking uniform limits of the distance functions of a Cauchy sequence. Their common limit is the distance to its zero set, by subsequences of closest points in the compact ball. Thus $\cH$ is compact, and probability laws on it are weakly compact.

Use a countable family $\mathcal F$ consisting of functions
\begin{equation}\label{cones}
             f(F)=\min\big(1,\min_{i\le l}\{c_i+\Dist(F,F_i)\}\big)
\end{equation}
with $F_i$ finite rational sets and $c_i$ rational in $[0,1]$. They are $1$-Lipschitz with range in $[0,1]$. Every test of that class is uniformly approximated by such functions, by choosing a net for the centers and rounding its values there. Thus equality on $\mathcal F$ determines a law, since bounded Lipschitz tests determine weak convergence on a compact metric space. For the latter fact one may approximate the indicator of a closed set $B$ from above by $(1-j\dist(\,\cdot\,,B))_+$ and rescale each approximant.

To test connectedness put
\[
 c(F)=\inf\{t>0:\text{every pair in }F\text{ admits a finite chain
                       in }F\text{ of steps }<t\}.
\]
Here a chain runs between the given points. Transferring chains to a set at distance $v$ changes each step by at most $2v$, including connecting the prescribed endpoints to their chosen nearby points. Hence $\Lip c\le2$. Distinct classes of points joined by such chains for fixed $t$ are relatively open and disjoint. Connectedness therefore implies $c(F)=0$. Conversely, a compact disconnected set splits into two nonempty disjoint compact pieces at positive distance, so $c(F)>0$. On a finite set compare the finitely many pairwise distances to find the least threshold for graph connectivity with steps at most the threshold. This gives $c$ exactly, with value zero for a singleton.

Impose on a probability law $\mu$ on $\cH$ the constraints
\begin{align}
 \int\left(c(F)+\dist(0,F)+1-\max_{x\in F}|x|\right)\dd\mu(F)&=0,\label{support}\\
 \left|\int T_\eta f\dd\mu-\E f(W)\right|&\le4\eta
                       \quad(f\in\mathcal F,\ \eta=2^{-j},\ j\ge1).\label{all}
\end{align}
All integrands have explicit Lipschitz bounds, by \eqref{Lip} or the bound $4$ in \eqref{support}. Lemma~\ref{evaluate} supplies their values on rational inputs and the scalar right hand data to arbitrary accuracy.

\begin{prop}\label{unique}
The sole solution of \eqref{support}--\eqref{all} is $\nu$.
\end{prop}
\begin{proof}
Existence follows from Proposition~\ref{soft} and the known support of $\nu$. For a solution take $F$ of law $\mu$ independent of the soup. Pointwise convergence in Proposition~\ref{soft} and bounded convergence in \eqref{all} give $\E f(\cD(F))=\E f(W)$ on the determining family. Thus $\cD(F)$ has law $W$. Almost surely $F$ is connected, contains zero and meets the sphere by \eqref{support}. Since $F\subset\cD(F)$ and Brownian motion stopped at first exit meets the sphere in exactly one point, the same is true of $F$. The characterization \eqref{recovery} now applies.
\end{proof}

\subsection{Finite linear inequalities}

Enumerate the constraints with the support test first, replacing absolute values and equalities by pairs of inequalities. For bounded encodings one may order data by total binary description length with ties broken lexicographically. Use the first $m$ inequalities in the form
\[
                   \int g_i\dd\mu\le t_i,\qquad i\le m .
\]
Choose a rational net of radius $v_m\le1/m$ so small that $v_m\Lip g_i\le1/m$ for each of these tests. Write $F_1,\ldots,F_N$ for its points. Replace $g_i(F_l)$ and $t_i$ by rationals $g_{il},t'_i$ within $1/m$. Take the polytope $\mathcal P_m$ of probability vectors $w$ with
\begin{equation}\label{lp}
                    \sum_{l=1}^N w_l g_{il}\le t'_i+3/m
                                      \qquad(i\le m).
\end{equation}
The nearest-net rounding of the true law, breaking ties by index, is feasible. Every rational feasible vector defines a rational law, and all feasible vectors give atomic laws. For an additional bounded Lipschitz objective with known constants include its Lipschitz constant in choosing $v_m$, and approximate its values to $1/m$. Its minimum and maximum over the polytope, rounded outwards by $2/m$, enclose the true integral. These are finite rational operations by elimination or vertex enumeration.

The widths of these enclosures tend to zero. Indeed any sequence of feasible laws at levels tending to infinity has a weakly convergent subsequence. Each limiting law satisfies every fixed inequality by continuity, since the total error in that inequality is at most $5/m$ once present. Proposition~\ref{unique} identifies the limit. Apply this to the minimizing and maximizing laws. This proves the second assertion of Theorem~\ref{lawthm}.

\subsection{Certifying the law itself}

Here is a single stopping rule for all normalized Lipschitz tests. For desired error $v\in(0,1)$ choose an auxiliary net of radius $h<v/16$ and levels in a rational grid in $[0,1]$ of mesh at most $h$ including both endpoints. Use all functions \eqref{cones} on this fixed net with those levels, a finite family $\mathcal F_v$. It approximates every normalized test to within $3h$, by the triangle inequality. For each $m$ enclose the range of each test over the feasible atomic laws using its values at the net points to accuracy $1/m$. Stop when $v_m<v/8$ and all these range enclosures have width less than $v/4$. This terminates by the same subsequence argument. Take any rational vertex of the nonempty bounded rational polytope.

For a normalized test, the discrepancy between the chosen vertex and the nearest-net rounding of $\nu$ is at most $6h+v/4$. Returning from that rounding to $\nu$ costs at most $v_m$. This proves the first assertion of Theorem~\ref{lawthm}. More generally, all laws satisfying the first $m$ inequalities up to error $1/m$ can be certified close to $\nu$ by the same argument using $4/m$ in \eqref{lp}. This provides a finite stability criterion even without an analytic modulus for inversion of the decoration operation.

\begin{cor}\label{joint}
For any finite list of rational intensities $0\le t_1\le\cdots\le t_b\le1$, let $K_i$ be $K$ decorated with all direct hits having soup marks at most $t_i$ in a common unit intensity soup. The law of $(K,K_1,\ldots,K_b)$ admits effective finite rational approximations in bounded Lipschitz distance for the maximum metric.
\end{cor}
\begin{proof}
Use common independent uniform intensity marks, and a second common family of marks for \eqref{thin}. In Proposition~\ref{soft} all errors for the full list are controlled by the bad loops for the unit soup. Thus the $4\eta$ bound holds for normalized joint tests, comparing truncated and exact decorations of $K$. For the truncated joint test the conditional expectation given $F$ has Lipschitz bound \eqref{Lip}, and evaluation at rational inputs follows as in Lemma~\ref{evaluate}. The added comparisons with intensity marks have null equality events. Apply Theorem~\ref{lawthm}, then take $\eta$ sufficiently small for a requested tolerance. Finally use a finite family of cones on a product net as above. Rational atomic laws can be enumerated until the finitely many strict tolerance tests succeed, since they are dense by rounding points and weights.
\end{proof}

This corollary concerns coupled decorations of a continuum range. It does not assert joint lattice convergence in the intensity parameter. The construction will next be applied to a different pair, consisting of $K$ and an independent Brownian range.

\section{Comparing loop-erased path weights}\label{weights}
\sectionmark{Path weights}

We turn to the lattice estimates that will certify upper and lower bounds on $\beta$. All constants used to compare probabilities at different scales will be covered by the single factor
\begin{equation}\label{big}
                         \Cstar=2^{10^{60}} .
\end{equation}
This large choice is convenient for keeping the costs of different path restrictions separate. We track the losses in each argument. The underlying loop factors are classical, see \cite[Chapter 9]{LL} and \cite{lawler}. We derive the identities needed here to fix the endpoint conventions.

\subsection{Erasing a bridge}

Let $U$ be a finite lattice domain. Let $Q_U$ be the transition matrix restricted to $U$, so $G_U=(I-Q_U)^{-1}$. For $S\subset U$ put
\[
                     F_U(S)=\det G_U[S,S],\qquad F_U(\varnothing)=1.
\]
For disjoint $A,S\subset U$, the strong Markov property upon hitting $A$ gives
\begin{equation}\label{schur}
 G_{U\setminus A}[S,S]=G_U[S,S]-
                   G_U[S,A]G_U[A,A]^{-1}G_U[A,S].
\end{equation}
Indeed $G_U[S,A]G_U[A,A]^{-1}$ is the matrix of first hitting probabilities on $A$ from $S$. All principal submatrices are invertible since $I-Q_U$ is symmetric positive definite. Taking determinants gives
\begin{equation}\label{factor}
                       F_U(A\cup S)=F_U(A) F_{U\setminus A}(S).
\end{equation}
In particular $F_U(S)$ is the product, in any order on $S$, of the diagonal Green functions with preceding sites removed. This also proves monotonicity in the domain.

Write $q(\gamma)=6^{-|\gamma|}$ for the weight of a nearest-neighbor path of $|\gamma|$ edges. For a simple path $\gamma$ to a specified exit site, the probability of its being the erasure of the walk to exit is
\begin{equation}\label{pathlaw}
                          q(\gamma) F_U(S),
\end{equation}
where $S$ is the set of its sites inside $U$. At each such site the original path has a segment from first arrival along the decomposition to last departure, avoiding all preceding sites. Summing these arbitrary return segments, including the empty one, gives exactly the successive diagonal factors. This decomposition is unique by the successive last visits. Similarly if summing the weights of all walks in $U$ from $x$ to $z\in U$ with a prescribed erasure, include $z$ in $S$. The terminal segment may return to $z$ any number of times before ending there. Summing over simple paths then gives $G_U(x,z)$, with no first-hit restriction at $z$.

\subsection{A bound for sites separated by a spherical gap}

\begin{lem}\label{det}
Suppose $B(b)\subset U$, $A\subset B(a)$ and $S\subset U\setminus B(b)$ with $b/a\ge8/7$. At sufficiently large scales,
\[
             1\le\frac{F_U(S)}{F_{U\setminus A}(S)}
                 =\frac{F_U(A)}{F_{U\setminus S}(A)}
                 \le 2^{10^{15}} .
\]
\end{lem}
\begin{proof}
The equality follows from \eqref{factor}. We may take both sets nonempty. Starting on $A$, hit $S$ and then return to $A$, killing on exit of $U$. Write $M$ for this substochastic kernel on $A$. It is the product
\[
 M=G_U[A,S]G_U[S,S]^{-1}G_U[S,A]G_U[A,A]^{-1}.
\]
By \eqref{schur} the ratio in the lemma equals $\det(I-M)^{-1}$. Each row sum is at most $0.90$ by \eqref{return} after hitting $S$. We need a bound on traces which is independent of the number of sites of $A$.

Each column extends harmonically to $B(b)$ by allowing any starting point there before the first hit of $S$. This applies to $M^j$, $j\ge1$, since the remaining transitions have nonnegative weights. The extended row sums are at most $(0.90)^j$, also at zero. To compare at $x\in A$ with zero, follow its radial line in at most four steps, each of length at most $0.48(b-|y|)$ from the current point $y$, shortening the last step. Indeed $1-(0.52)^4>7/8$. Use nearest lattice points and apply Lemma~\ref{harnack} in balls of radii $0.99(b-|y|)$, which still put the next point in the inner half for large $b$. Consequently
\[
             \tr M^j\le \sum_{x\in A}100^4 M^j(0,x)
                         \le100^4(0.90)^j ,
\]
where the notation at zero uses the extension. The spectral radius is below one, so the log of the determinant ratio is
$\sum_{j\ge1}\tr M^j/j\le100^4\log 10$ by the power series for the logarithm, giving the stated bound.
\end{proof}

\subsection{Prefixes and conditioning}

For a simple prefix $\gamma$ ending at $x$ inside $U$, put $A$ equal to its vertices before $x$. Its probability as an initial path of the erasure to exit from $U$ is
\begin{equation}\label{prefix}
                    q(\gamma) F_U(A)\PP_x(T_A>\tau_U).
\end{equation}
This follows from summing the return segments before $x$. From $x$ the rest, including the possible returns to $x$, is the erasure of a walk conditioned to avoid $A$ up to exit. For an ordinary walk the continuation is unconditioned.

\begin{cor}\label{prefixcomp}
For first-exit prefixes at radius $a$ the probabilities of any event for two terminal radii both at least $8a/7$ differ by at most a multiplicative factor
\[
                             D_0=2^{10^{16}}
\]
in either direction, at large scales. Either terminal radius may be infinite.
\end{cor}
\begin{proof}
For two finite radii use Lemma~\ref{det} on the smaller ball and its exterior in the larger one to compare the factors $F_U(A)$ in \eqref{prefix}. The bigger domain's escape factor is at most that for the smaller one and at least $1/10$ times it. Indeed on leaving the smaller ball the probability of ever returning to $B(a)$ is at most $0.90$ by \eqref{return}. These bounds are independent of the larger terminal radius. Sum over prescribed prefixes and pass to infinity by stabilization of the finite erasures. At a fixed $a$ there are only finitely many possible simple prefixes.
\end{proof}

\section{Suffixes and two separated connections}\label{suffix}
\sectionmark{Suffix laws}

An avoidance event on a long annulus must be compared with a fresh event in which both walks started from zero. Retaining the \emph{last} outward passage from a smaller ball leaves a bridge ending on the inner side of the sphere. The following formula permits restrictions on that bridge even for very irregular suffixes.

\subsection{Exact suffix mass}

Let $U=B(R)$, $h\ge8r$, $R\ge2h$. Fix a possible first-exit prefix at $r$ of $K_R$ with tip $x$ and preceding vertices $A$. For a possible suffix $\eta$ at $h$, let $z$ be its first site and $S$ its sites after $z$ excluding the exit. Thus
\[
             h-1\le |z|<h,\qquad S\subset U\setminus B(h).
\]
Use $p_A(x)=\PP_x(T_A>\tau_U)$. The conditional mass of this suffix is
\begin{equation}\label{suffixmass}
  q(\eta)\,F_{U\setminus A}(S)
                   \frac{G_{U\setminus(A\cup S)}(x,z)}{p_A(x)} .
\end{equation}
To verify this, sum over all possible simple connecting paths from $x$ through $z$ avoiding $A\cup S$. Use \eqref{pathlaw} for the continuation in $U\setminus A$ and divide by $p_A(x)$ as required by \eqref{prefix}. Factor off $S$ first by \eqref{factor}. The remaining sum is over erasures of ordinary walks ending at $z$, with the diagonal factor at $z$ included. It gives precisely the Green function in \eqref{suffixmass}. Since everything after $z$ in $\eta$ is outside $B(h)$, there is no restriction on earlier visits of the connector to $B(h)$.

For the fresh suffix mass, meaning its law without conditioning on a prefix, use $x=0$, $A=\varnothing$. For ordinary walk omit the determinant and use $G_U(x,z)$ without deleting any sites, with denominator one. This follows by summing over the time of the last visit in $B(h)$ and using the product rule for step weights. The ordinary path may have visited its future sites earlier.

In either case a lower bound on the Green function obtained by restricting the raw walks to a region gives a lower bound on the mass with the corresponding connector constrained to that region. For loop erasure the simple connecting path is the erasure of the restricted walk in this sum, hence stays in the same region. This use of \eqref{suffixmass} does not impose an extra restriction on any of the return factors already included for $S$.

\begin{lem}\label{dom}
For either path, conditionally on any possible prefix at $r$, each suffix at $h$ has mass at most $10^5$ times its fresh mass.
\end{lem}
\begin{proof}
To reach $z$ from $x$ one must leave $B(2r)$. The probability of leaving it before hitting $A$ is at most $3p_A(x)$, since from its exit the chance of never returning to $B(r)$ is at least $1/3$ by \eqref{return}. Drop $A$ after this exit. The function $G_{U\setminus S}(\cdot,z)$ is harmonic with nonnegative exit data on $B(6r)$. By Lemma~\ref{harnack} its value at the exit from $B(2r)$ is at most $100$ times its value at zero. The determinant can only decrease on removing $A$. In the ordinary case the argument just omits the two obstacles. These bounds suffice.
\end{proof}

\subsection{Connecting good prefixes to given suffixes}

Give the erased path sign $+$ and the ordinary path sign $-$. On either path let $\chi(y)$ be its signed first coordinate, so $\chi(y)=y_1$ or $-y_1$, respectively. Call two prefixes at $r$ \emph{good} if the ordinary prefix after time zero avoids the entire erased prefix, and both satisfy
\begin{equation}\label{good}
                   \chi(y)\ge 0.5r\quad\text{when } |y|\ge0.94r .
\end{equation}

\begin{lem}\label{glue}
Take $h=8r$. Fix good prefixes and two disjoint suffixes at $h$, each satisfying
\begin{equation}\label{inner}
                 \chi(y)>0.8|y|\quad\text{when } |y|\le12r .
\end{equation}
Given the prefixes, the mass of this suffix pair with connections producing full paths disjoint after the start is at least $2^{-10^{40}}$ times the product of the fresh suffix masses. Each connector can in addition be required to stay in
\[
                  0.95r<|y|<9r,\qquad \chi(y)>0.3r .
\]
\end{lem}

\begin{proof}
The two specified regions are disjoint. A connector there cannot hit the opposite prefix by \eqref{good}, or the opposite suffix by \eqref{inner}. The given prefixes are far inside the suffixes. It therefore suffices to compare the mass for each path separately.

Use the symbols $x,A,z,S$ above, treating $A,S$ as empty obstacles for the ordinary walk. Let $a=10^{-4}r$ and let $p_x,p_z$ be the probabilities of leaving $B(x,a),B(z,a)$ without hitting $A,S$ respectively. The conditional denominator in \eqref{suffixmass} is at most $p_x$. For the fresh Green function, reverse the walk, stop at the small exit at $z$, drop the obstacle and use \eqref{green}. This gives
\begin{equation}\label{zg}
                       G_{U\setminus S}(0,z)\le 10p_z/r .
\end{equation}
We need to retain the possibly small factor $p_z$ in both estimates.

Sum walks in the restricted Green function starting at $x$ up to the small exit there, and reversed walks from $z$ up to its small exit. At $x$ the supporting plane applies since $A\subset B(r)$. At $z$ the inward sphere condition applies since $S$ lies outside $B(8r)$. By Lemma~\ref{direction} we can retain masses at least $p_x/100$ and $p_z/100$ of these segments, ending at $x',z'$ with
\[
                 |x'|\ge r+a/200,\qquad |z'|\le8r-a/200 .
\]
The short segments obey the connector requirements with room to spare, by \eqref{good} and \eqref{inner}. Neither segment meets the distant obstacle. The direction cosines $\chi(x')/|x'|$ and $\chi(z')/|z'|$ exceed $0.49$ and $0.79$, respectively, for large $r$.

Connect $x'$ and $z'$ radially to radius $4r$ and join the resulting points by shorter spherical arcs through the signed first axis on that sphere. The signed direction cosine on these arcs is at least the smaller of the endpoint values. The resulting curve has length at most $100r$. A $10^{-16}r$-tube about it stays strictly between radii $r$ and $8r$, inside the required region, and hence misses both obstacles. Lemma~\ref{tube} gives a middle Green function at least $2^{-10^{30}}/r$.

Products of these three sums count distinct walks. Indeed the first small exit and the first reversed small exit are uniquely readable from any concatenated walk, since the small balls are disjoint. Thus the restricted Green function is at least
\[
                      \frac{p_xp_z}{10^4}\frac{2^{-10^{30}}}{r}.
\]
Divide by the denominator at most $p_x$ and compare with \eqref{zg}. The determinant in the erased case costs at most $2^{10^{15}}$ in reciprocal probability by Lemma~\ref{det}. Both single-path comparisons multiplied together cost less than $2^{10^{40}}$, as claimed. Zero fresh masses need no comparison.
\end{proof}

\section{Three further path restrictions}\label{join}
\sectionmark{Path restrictions}

We record two estimates with specified factors for use in certifying enclosures. The third has a qualitative constant and will be used only to prove termination.

\begin{lem}[A prefix before a suffix]\label{early}
For a fresh path to radius $R$, ordinary or erased, condition on a suffix of positive probability at $h$, where $R\ge2h$. With probability at least $D_1^{-1}$, where
\[
                              D_1=2^{10^{35}},
\]
the preceding path from zero through $z$ is contained in $B(2h)$.
\end{lem}
\begin{proof}
Use \eqref{suffixmass} in the fresh case. Only its bridge sum has to be restricted. Take the reversed short segment at $z$ with $a=10^{-4}h$ and probability $p_z$ as in Lemma~\ref{glue}. The unrestricted bridge sum is at most $10p_z/h$ by reversal and \eqref{green}. By Lemma~\ref{direction} at least $p_z/100$ of the initial segments from $z$ survive to a small exit inside radius $h-a/200$. Join each exit radially to zero. Its $10^{-16}h$-tube stays inside $B(h)$, hence off $S$. The initial segment lies in $B(2h)$. Reversing and using Lemma~\ref{tube} gives the lower bound $p_z 2^{-10^{30}}/(100h)$ for the restricted sum. The initial cut is unique as before. This proves the comparison, also without obstacles in the ordinary case.
\end{proof}

\begin{lem}[Outward continuation]\label{out}
Given any possible first-exit prefix at $a$ for loop erasure stopped at $b\ge4a/3$, with probability at least $D_1^{-1}$ the rest of the erasure stays outside $B(0.9a)$.
\end{lem}
\begin{proof}
Generate the continuation from its tip $x$ by a walk conditioned to avoid the prefix before $x$. Its conditioning probability is at most the probability of avoiding this obstacle through exit from $B(x,10^{-4}a)$. At least $1/100$ of that mass exits with radius at least $a+10^{-6}a$, by Lemma~\ref{direction} with outward normal. From there follow a radial tube to a small neighborhood of radius $5a/4$, keeping the tube outside $B(a)$ and inside $B(b)$. A tube radius $10^{-8}a$ suffices. Use the traversal conclusion of Lemma~\ref{tube}, then require no return to $B(a)$, with probability at least $1/10$ by \eqref{return}. The initial segment stayed outside $B(0.9a)$, as does the whole resulting continuation and hence its erasure. Dividing by the conditioning probability gives the assertion.
\end{proof}

\subsection{Disjoint connections from zero}

A different restriction is needed to make the inner collar of the lower test have positive probability on the scale of the escape event. The tips may be on arbitrary sides of the ball. Here the freedom to separate two arcs in three dimensions is useful.

\begin{lem}\label{route}
Let $H=128r$ and $R\ge2H$. Condition two fresh paths on disjoint suffixes at $H$, of positive mass. Suppose each initial site has distance at least $\kappa H$ from the entire opposite suffix, for some fixed $0<\kappa<1/10$. For large $r$ there is conditional probability at least $c(\kappa)>0$ that
\begin{enumerate}
\item both preceding paths stay in $B(2H)$,
\item the full traces have no point in common at radii at least $2r$, and
\item throughout $2r\le |y|\le14r$ both have $\chi(y)>0.9|y|$.
\end{enumerate}
\end{lem}
\begin{proof}
At each tip $z$ run a reversed short segment to its first exit from the ball of radius $a=\kappa H/1000$ about $z$, avoiding its own $S$ when relevant. The two balls are disjoint and miss the opposite suffix. As in Lemma~\ref{early}, for mass at least $p_z/100$ the exit has radius at most $H-a/200$. The unrestricted denominator for that bridge is at most $10p_z/H$.

We describe the tubes for the rest of the reversed walks. Divide spatial lengths by $H$ for the geometric construction. From each small exit move radially inward to the sphere of radius $1-\kappa/10$. Each of these segments lies within $\kappa/5$ of its own tip for large scales, so they stay separated from the other segment and the other tip ball. Each stays strictly inside the unit sphere. The sites of both suffixes other than their initial sites are on or outside that sphere. The two initial sites have radius at least $1-1/H$ in these units and thus also lie beyond these radial segments at sufficiently large scales.

Join the resulting points to the positive and negative first-axis points, respectively, at radius $16/128$. The interiors of the two joining arcs can lie in the open annulus between $16/128$ and $1-\kappa/10$. They can be chosen polygonal and disjoint. To see this, begin each arc with short end segments entering the annulus and connect their inner endpoints by a polygonal path in the open annulus. Perturb the finitely many free vertices in small open balls so nonadjacent segments on different paths do not meet. After subdividing as needed to give each segment a movable endpoint, intersection requires coplanarity of their four endpoints, which can be excluded by general position. The short end segments can be fixed in disjoint neighborhoods of the prescribed endpoints. Continue along the two axes to zero.

For fixed normalized data the middle arcs are compact, have positive clearance from the two outer tip balls and the sphere, and avoid the opposite path away from zero. The axial parts have strict room for the required direction cosines on $[2/128,14/128]$. The two tubes can overlap near zero, where no separation is required. Choose their radii small enough so they do not overlap at radius at least $2/128$, do not meet the opposite tip balls and satisfy the cosine restriction. These claims use the radial segments only from the small exits onward, since the short initial walks were dealt with separately.

For uniformity consider limiting normalized pairs of tips on the unit sphere separated by at least $\kappa$, with small exit displacements of length $\kappa/1000$ and inward projection at least $1/200$ times that length. This parameter set is compact. For each configuration all strict clearances persist for nearby data, joining the moved starting points to the fixed arcs by short segments and decreasing tube radii if needed. A finite cover gives a uniform positive relative tube radius and bounded relative length. The original good small exits have inward projection at least $a/100$ and length in $[a,a+1]$, so the same cover works for all large $r$ by subsequences. This argument also accommodates lattice rounding.

Apply the last assertion of Lemma~\ref{tube} to obtain a middle Green function at least $c'(\kappa)/H$ for each path. Multiplication by the reversed short-segment masses and comparison with $10p_z/H$ cancels each $p_z$. For the erased path restriction to these tubes is preserved by erasing. The path choices are independent given their suffixes, and the uniform tube estimates apply for every admissible pair of small exits. This proves the lemma.
\end{proof}

\section{Two tests that enclose the exponent}\label{tests}
\sectionmark{Two tests}

Take $s=2^k$ with integer $k\ge20$. In Theorem~\ref{hit} choose
\[
              \eps=s^{-2},\qquad d=s^{-8},\qquad
              \rho=\rho(d,\eps).
\]
For two compact sets write
\begin{equation}\label{margin}
   M_a(F,G)=\min_{a\le|y|\le2}
                  \max\{\dist(y,F),\dist(y,G)\}.
\end{equation}
The margin is positive exactly when there is no common point in that closed annulus. It is $1$-Lipschitz in the maximum of the Hausdorff distances. Use independent $K$ and Brownian motion. Write $W'$ for the Brownian range through first exit from $B(1/3)$, and $W$ as before for the range to the unit sphere. Define
\begin{equation}\label{us}
       U_s=100s^{-2}+\E\min\{1,10 M_{20/s}(K,W')/\rho\}.
\end{equation}
For the second test give $K$ the plus sign and $W$ the minus sign, with $\chi$ as in Section~\ref{suffix}. Let $L_s$ be the probability of all three conditions
\begin{enumerate}
\item $K$ and $W$ have no common point of radius at least $3/s$,
\item for both traces, $\chi(y)>0.8|y|$ if $3/s\le|y|\le12/s$,
\item for both traces, $\chi(y)>0.55$ if $|y|\ge0.80$.
\end{enumerate}
The use of the shorter Brownian path in $U_s$ leaves room for a local hit test. The collars in $L_s$ permit disjoint gluing at the inside and give good prefixes for the next scale at the outside.

For a pair $(F,G)$ in the closed ball of radius two define $m_s(F,G)$ as the minimum of $M_{3/s}(F,G)$ and the four distances from the two traces to their respective closed forbidden sets
\begin{align*}
 &\{3/s\le |y|\le12/s,\ \chi(y)\le0.8|y|\},\\
 &\{0.80\le |y|\le2,\ \chi(y)\le0.55\}.
\end{align*}
This is a continuous nonnegative function, and $L_s=\PP(m_s(K,W)>0)$. These margins can be enclosed for finite rational inputs using explicit nets. In spherical coordinates with axis given by the sign, the first forbidden set has radial interval $[3/s,12/s]$ and direction cosine in $[-1,0.8]$. For the second use radius $r\in[0.80,2]$ and cosine in $[-1,0.55/r]$. In both cases generate the cosine by affine interpolation between its endpoints with parameter in $[0,1]$, and take a full turn in azimuth. For the annulus in \eqref{margin} use the full cosine interval. These parametrizations on compact boxes admit rational enclosures by subdivision, using $|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$ on nonnegative arguments and the elementary series for sine and cosine. Distance to a fixed finite set and the maximum of two such distances are $1$-Lipschitz in the spatial point. The minimum over the boxes is therefore enclosed to any accuracy. Thus by Theorem~\ref{lawthm} and Lemma~\ref{evaluate} we have effective evaluation of $U_s$ and of
\begin{equation}\label{lowercut}
          L_{s,m}=\E\min(1,m\,m_s(K,W))\uparrow L_s
                       \quad(m\to\infty).
\end{equation}
Indeed first integrate over the Brownian range at a rational input for $K$. This preserves the known Lipschitz bound in that input. No upper evaluation of the probability of the open lower event is required.

\begin{thm}[Two-sided enclosure]\label{interval}
With the specified $\Cstar$ of \eqref{big}, for each $s$ as above,
\begin{equation}\label{bounds}
       \boxed{\displaystyle
          \frac{-\log(\Cstar U_s)}{\log(3s/4)}
                  \le \alpha \le
          \frac{-\log(L_s/\Cstar)}{\log(7s/8)} .}
\end{equation}
When $L_s=0$ the right side is interpreted as $+\infty$.
\end{thm}

\subsection{From a near hit to an upper probability}

Work at $R=sr$ with integer $r\to\infty$ at fixed $s$. Let $A_{r,s}$ denote the probability that $K_R$ and $W_{R/2}$ have no common vertex at radii at least $16r$. We claim
\begin{equation}\label{upperlim}
                         \limsup_{r\to\infty} A_{r,s}\le U_s .
\end{equation}
Compute the margin in \eqref{us} instead for $K_R/R$ and $W_{R/3}/R$. Its cutoff expectation converges to the continuum expectation by joint weak convergence. Unless the cutoff is one, there is a vertex of the ordinary walk by exit at $R/3$, of scaled radius at least $19/s$, at scaled distance at most $\rho$ from the erasure. This follows by using a minimizing point of radius at least $20/s$ and the two distances less than $\rho/10$.

Reveal the erasure and take the first such approach of the ordinary walk. This time is a stopping time, even though the minimizing point itself was selected using the whole pair. The walk must move at least $d$ in scaled coordinates before reaching radius $1/2$. Through exit from the local $d$-ball it stays outside radius $16/s$, since $19/s-d-1/R>16/s$ for large $r$. On the avoidance event this local test misses. Theorem~\ref{hit} and the strong Markov property bound the probability of the approach and such a miss by $2\eps$. This proves \eqref{upperlim} using $2\eps\le100s^{-2}$.

\subsection{The left inequality}

Start with $E^\infty_{3R/4}$. Shorten the ordinary walk to radius $R/2$ and replace the erased prefix through $3R/4$ by that of $K_R$, at cost at most $D_0$ by Corollary~\ref{prefixcomp}. Given the latter prefix the continuation may be forced to stay beyond $0.9(3R/4)>R/2+1$ with probability at least $1/D_1$ by Lemma~\ref{out}. Thus
\[
     E^\infty_{3R/4}\le D_0D_1\,
        \PP\{W_{R/2}\text{ after time zero avoids }K_R\}.
\]
Reveal the two prefixes through $r$. Their necessary avoidance has probability at most $D_0 E_r^\infty$. Given the prefixes it is necessary that the remaining ordinary walk avoid the erased suffix at $8r$. By Lemma~\ref{dom} its conditional erased suffix law is dominated by $10^5$ times the fresh law. For each such suffix the ordinary avoidance probability from the ordinary prefix tip is at most $100$ times that from zero by Lemma~\ref{harnack} in $B(6r)$, since the suffix stays outside $B(8r-1)$. Conditional independence of the continuations permits these comparisons successively.

Given a fresh erased suffix, we may require its preceding path to stay inside $B(16r)$ at cost at most $D_1$ by Lemma~\ref{early}, independently of the fresh ordinary path. Avoidance of the suffix now implies no intersection at radii at least $16r$. Combining,
\[
                    E^\infty_{3R/4}
                \le 10^7 D_0^2D_1^2 A_{r,s} E_r^\infty .
\]
Since $U_s>0$, \eqref{upperlim} gives $A_{r,s}\le 2U_s$ for all large $r$. The total factor $2\cdot10^7D_0^2D_1^2$ is smaller than $\Cstar$. Iterate at radii multiplied by $q_+=3s/4$, an integer. Starting at any fixed sufficiently large $r$, \eqref{powers} gives
\[
        q_+^{-\alpha}
         =\lim_{j\to\infty}\left(\frac{E^\infty_{q_+^j r}}{E_r^\infty}\right)^{1/j}
                           \le\Cstar U_s.
\]
This is the left inequality of \eqref{bounds}.

\subsection{The right inequality}

Let $G^*_t$ be the probability of good prefixes at $t$ in the infinite experiment, using \eqref{good}. It is positive for large $t$, for instance by prescribing straight initial steps in opposite directions and making the generating walk of the erasure never revisit the prescribed segment by transience. For this last requirement the walk can first be continued straight to radius $3t$ and \eqref{return} applied there to $B(t+2)$.

If $L_s>0$, the fresh finite paths to $R$ satisfy $m_s(K_R/R,W_R/R)>0$ with probability at least $L_s/2$ for all sufficiently large $r$, by the open-set inequality. Such pairs have disjoint suffixes at $8r$ satisfying \eqref{inner}. The product fresh suffix law thus assigns mass at least $L_s/2$ to these suffix conditions together with the outer coordinate condition on the suffixes. For each good pair of finite prefixes at $r$, apply Lemma~\ref{glue} and sum over the admissible suffix pairs. We obtain conditional probability at least $2^{-10^{40}}L_s/2$ of avoiding paths that are good through $7R/8$. Indeed the connectors have radii below $9r$, and
\[
                      0.94(7/8)>0.80,\qquad 0.55>(7/8)/2.
\]
Every point subject to the new outer condition belongs to the given suffixes.

Transfer the prefix laws at $r$ and at $7R/8$ by Corollary~\ref{prefixcomp}. The ordinary prefixes are unchanged. Since $2 D_0^2\,2^{10^{40}}<\Cstar$, we have for all large $r$
\[
                        G^*_{7sr/8}\ge(L_s/\Cstar)G^*_r .
\]
Iterate with integer multiplier $q_-=7s/8$. The upper bound $G^*_t\le E^\infty_t\lesssim t^{-\alpha}$ implies $L_s/\Cstar\le q_-^{-\alpha}$ by taking $j$th roots. This proves Theorem~\ref{interval}.

The two comparisons require no effective threshold on $r$. At each fixed multiplier such a threshold exists, and the comparison thereafter can be repeated indefinitely. Taking roots removes the unknown starting radius.

\section{The rate for the upper test}\label{upper}
\sectionmark{The upper probability}

We now show that both tests have the right order up to constants. These arguments are needed to establish termination of the series prescription. No comparison constant from this section or the next enters a rational bound.

\begin{prop}\label{up}
For $s=2^k$, $k\ge20$, one has $U_s\lesssim s^{-\alpha}$.
\end{prop}

A complication is that the Brownian path in \eqref{us} stops at radius $1/3$. The nonintersection estimate in \eqref{powers} uses two paths stopped at the same radius. We must extend the shorter path at bounded relative cost.

\subsection{An extension estimate}

For dyadic $h,R$ write
\[
       f(h,R)=\PP\{K_R,\ W_{R/3}\text{ have no common vertex at }
                                |y|\ge h\}.
\]
For each fixed dyadic ratio $R/h\ge64$ we claim
\begin{equation}\label{fbound}
                    \limsup_{h\to\infty} f(h,R)
                            \le C_1 (h/R)^\alpha
\end{equation}
with $C_1$ independent of the ratio. Here and below the limit for this argument is along dyadic $h$.

Let $a=R/16$. A necessary event $B$ is avoidance at radii at least $h$ by the two prefixes at $a$. Its probability is at most $C_2 f(h,a)$. To see this, retain only the erased prefix through $a/2$ and the ordinary prefix through $a/3$. The avoidance of these shorter prefixes is necessary. By Corollary~\ref{prefixcomp} we can change the erased prefix law to that for $K_a$ at cost at most $D_0$. By Lemma~\ref{out} the rest of $K_a$ can then be required to stay outside radius $0.9(a/2)>a/3+1$ at cost at most $D_1$. Thus $C_2=D_0D_1$ suffices.

Reveal both prefixes at $a$ and then the ordinary walk through its first exit $v$ at radius $R/3$. We will bound the probability that $K_R$ meets a thin tube about the segment
\[
                       [v,2Rv/|v|].
\]
In making this bound we have not conditioned on avoidance beyond the two prefixes. The erased continuation is generated by a walk from its tip at $a$ conditioned to avoid the preceding sites $A$. Up to radius $2a$ that walk cannot reach the tube if its radius is below $R/20$. From any exit point at $2a$ the remaining avoidance probability of $A$ is at least $1/3$, by \eqref{return}. Thus given this exit point under the conditioned law, subsequent events have probability at most three times their ordinary probability. We may test the entire generating walk, since erasure only removes sites.

For every $p>0$ there is $\gamma\in(0,1/20)$ such that for all large $R$ the conditional probability of meeting the $\gamma R$-tube is at most $p$, uniformly over these histories. Otherwise we could take $\gamma\downarrow0$, $R\to\infty$, and offending unconditioned starts at radius $2a$ and segments with hit probabilities bounded below by $p/3$. Pass to a subsequence of convergent scaled starting points and directions. The limiting Brownian path starts at radius $1/8$, and the limiting segment starts at radius $1/3$. Brownian motion in three dimensions hits no point of this segment almost surely. Indeed its projection perpendicular to the supporting line is planar Brownian motion, which avoids a fixed point at all strictly positive times. This last assertion follows by stopping the logarithm of distance on nested circles, shrinking the inner radius and then sending the outer radius to infinity. For a projected start at the point, first wait a positive rational time and take a countable union. A hit at time zero is excluded by the radii.

The stopped Brownian range is compact and therefore has positive distance from the segment almost surely. The invariance principle through exit of the unit ball, applied first to closed neighborhoods of fixed radius and then shrinking the radius, contradicts the lower bound. This proves uniformity.

When the tube is clear, the ordinary walk can continue in it to radius $R$ with probability at least $q_p>0$ independent of $R$ and the histories. Apply the traversal part of Lemma~\ref{tube} to a subsegment extending, for example, to radius $3R/2$, using the free walk and then stopping it at $R$. If the two paths were avoiding outside $h$ to the shorter stopping time, the extension now avoids the erased suffix at $2h$, all of whose vertices have radius at least $2h-1\ge h$.

\subsection{Iteration}

The bad tube event need only be counted together with $B$, which was measurable before revealing the erased continuation. Consequently
\[
        E(2h,R)\ge q_p\big(f(h,R)-p\,\PP(B)\big)
\]
and hence
\begin{equation}\label{fstep}
             f(h,R)\le q_p^{-1}E(2h,R)+p C_2 f(h,R/16).
\end{equation}
This placement of the factor $p$ is important. An absolute error $p$ at the outer scale would not be small compared with the escape probability for all ratios.

Choose $p C_2<1/32$. Iterate downwards until the ratio is below $64$, using the trivial bound one at the last scale. By \eqref{powers}, the successive terms are bounded by a constant times
\[
                (h/R)^\alpha (16^\alpha p C_2)^j
\]
at the $j$th step. The last trivial term also has this form up to a fixed factor since its ratio is bounded. As $\alpha<1$, the geometric ratio is below $1/2$. For a fixed initial ratio only finitely many large-scale thresholds were used. This proves \eqref{fbound}.

\begin{proof}[Proof of Proposition~\ref{up}]
Take $R=sr$ with dyadic $r$ and compare the bounded continuous expectation in \eqref{us} with its lattice version as $r\to\infty$. Any common vertex at radius at least $32r$ makes the lattice margin zero. Thus the expectation is at most $\limsup f(32r,R)\lesssim s^{-\alpha}$. Since $100s^{-2}$ obeys the same bound, this proves the proposition.
\end{proof}

\section{The rate for the lower test}\label{lower}
\sectionmark{The lower probability}

\begin{prop}\label{low}
For all sufficiently large dyadic $s$, $L_s\gtrsim s^{-\alpha}$.
\end{prop}

There are two reasons a lower bound for finite paths does not immediately settle this proposition. An unconditional error estimate on a bad return near the inside of an annulus can exceed the probability under study. Also a sequence of avoiding lattice paths may converge to intersecting compact sets. We address these issues separately.

\subsection{Obtaining separated outer portions}

Take $r$ tending to infinity through dyadic integers at fixed $s$, with $R=sr$ and $H=128r$. Write $T(h,R)$ for the probability that the suffixes at $h$ of fresh independent $K_R,W_R$ are disjoint. For dyadic $h\le R/8$ and large $h$,
\begin{equation}\label{two}
                         T(h,R)\lesssim(h/R)^\alpha.
\end{equation}
Indeed, condition on the two suffixes. By Lemma~\ref{early} the preceding ordinary path can be kept inside $B(2h)$ at bounded cost. The entire ordinary path then avoids the erased suffix at $4h$, a subset of the erased suffix at $h$ and at distance at least $4h-1$ from zero. Apply \eqref{powers} to $E(4h,R)$. For $h>R/8$ up to $R$ the trivial bound suffices.

Let $\mathcal S$ be the event that the two suffixes at $H$ are disjoint and satisfy the outer coordinate condition \eqref{sep} on the suffixes alone. Then
\begin{equation}\label{suffixlower}
                        \PP(\mathcal S)\ge c_1s^{-\alpha}
\end{equation}
for some absolute $c_1>0$. To see this, consider global separated avoidance at $R$ in \eqref{sep}, of probability at least $c_0 E_R$. The prefixes through $r$ must avoid, with probability at most $D_0 E_r^\infty$ by Corollary~\ref{prefixcomp}. Given those prefixes, Lemma~\ref{dom} bounds the conditional suffix pair law by $10^{10}$ times the fresh suffix pair law. Global separated avoidance entails $\mathcal S$. Dividing the resulting inequality by the prefix bound and using \eqref{powers} gives \eqref{suffixlower}.

\subsection{Protecting the inner tips}

We next impose distance at least $\kappa H$ from each initial suffix site to the opposite suffix while retaining at least half of \eqref{suffixlower}, for a fixed $\kappa>0$ independent of $s$. First control late returns. Choose a large dyadic integer $J$. For each dyadic $u$ with $JH\le u\le R$ let $B_u$ be the event that either path returns to $B(2H)$ after first reaching radius $u$ but before first reaching $2u$ or ending, whichever is earlier. It has probability $O(H/u)$. For the erased path this follows because any such return entails a return by its generating walk after the latter's first exit from $B(u)$. Use \eqref{return} and the Markov property for the two ordinary walks.

If $u<R/32$, condition on both prefixes to $2u$, which determine $B_u$. Disjointness of the suffixes at $H$ implies disjointness at $16u$. The conditional probability of the latter is at most a fixed constant times $(u/R)^\alpha$ by Lemma~\ref{dom} and \eqref{two}, using the trivial extension of \eqref{two} where necessary. If $u\ge R/32$, the factor $(u/R)^\alpha$ can be inserted by increasing the constant. Therefore
\begin{align}
   \PP\left(\mathcal S\cap\bigcup_{u\ge JH} B_u\right)
     &\le C_3\sum_{\substack{JH\le u\le R\\ u\ {\rm dyadic}}}
                          (H/u)(u/R)^\alpha \notag\\
     &\le C_4 J^{\alpha-1}s^{-\alpha} .\label{returns}
\end{align}
Here the union has the same dyadic range as the sum. Any return after reaching $JH$ is counted, by using the highest dyadic radius reached before that return. The exponent $\alpha<1$ allows us to fix $J$ so the last expression is less than $c_1s^{-\alpha}/4$.

For $s$ sufficiently large the two prefixes through $JH$ now suffice to detect a close approach of the tips on the complement of the late returns. More precisely take in each such prefix its last site inside $B(H)$. Off the returns this is the actual initial suffix site. No portion after the prefix can be within $\kappa H$ of it if $\kappa<1/10$. Without conditioning on the absence of returns, each of these truncated tips is independent of the opposite prefix, and has radius at least $H-1$. By \eqref{return} the probability that either truncated tip is within $\kappa H$ of the opposite prefix is $O(\kappa)$. We may use a ball of radius $2\kappa H$ and bound an erased prefix by its whole generating walk. The estimate holds for large $H$ at fixed $\kappa$.

This last event depends only on the prefixes at $JH$. Conditioning on those prefixes and using disjointness at $8JH$ as before bounds its joint probability with $\mathcal S$ by $C_J\kappa s^{-\alpha}$ for all sufficiently large $s$. The constant is independent of $\kappa$. Choose $\kappa$ so this is less than $c_1s^{-\alpha}/4$. Together with \eqref{returns} this proves the claimed protection of the tips. We have used returns and truncated tips only to estimate the probability of a condition on the suffixes themselves. No further conditioning on their preceding paths is retained.

\subsection{Passage to an open continuum event}

Apply Lemma~\ref{route} to the protected suffixes. We obtain probability at least $c_2s^{-\alpha}$, with $c_2>0$ independent of $s$, of the following lattice conditions.
\begin{enumerate}
\item There is no intersection at radii at least $2r$.
\item On both traces $\chi(y)>0.9|y|$ throughout $[2r,14r]$ in radius.
\item The two outer caps in \eqref{sep} hold for the full traces.
\end{enumerate}
The last assertion uses $2H<3R/4$ for large $s$ and the confinement in Lemma~\ref{route}.

Fix such an $s$. Choose rational $\eps,d$ in Theorem~\ref{hit} with $2\eps<c_2s^{-\alpha}/2$ and $d<1/(100s)$. Write $\rho'=\rho(d,\eps)$. These parameters are used only for this proof. Reveal $K_R$ and consider the first vertex of the ordinary walk at scaled radius in $[5/(2s),0.85]$ and within scaled distance $\rho'$ of $K_R/R$. On the first lattice condition any such approach is followed by a miss of the local test, since the walk must leave the $d$-ball before its terminal exit and the local walk stays outside radius $2/s$ through that small exit. As in \eqref{upperlim}, the joint probability of the approach and the lattice conditions is at most $2\eps$. At higher radii the opposite outer caps preclude a near approach.

After excluding these approaches the scaled simultaneous margin $M_{3/s}$ is at least $\rho'/4$. Otherwise both sets have vertices within $\rho'/4$ of a common test point and the ordinary vertex is in the excluded band or in the protected outer region. The four individual cap distances also have positive lower bounds at fixed $s$. For instance the closed set of points in the ball of radius two satisfying
\[
           |y|\le2/s\quad\text{or}\quad |y|\ge14/s
                       \quad\text{or}\quad\chi(y)\ge0.9|y|
\]
is disjoint from the compact inner forbidden set for that sign. For the outer condition use $|y|\le3/4$ or $\chi(y)\ge2/3$.

There is therefore $v_s>0$ such that for all sufficiently large dyadic $r$
\[
              \PP\{m_s(K_R/R,W_R/R)\ge v_s\}
                            \ge c_2s^{-\alpha}/2 .
\]
The event with this fixed positive margin is closed. The closed-set inequality for weak convergence transfers the lower bound to the continuum. It implies $L_s\ge c_2s^{-\alpha}/2$, proving Proposition~\ref{low}. The switch to a closed event with a positive margin is what permits this direction of the limit inequality.

\section{The coefficient rule and its error}\label{answer}
\sectionmark{The series}

We give the finite prescription for \eqref{series}. It can be read independently of the path comparisons once the two assertions
\[
 \frac{-\log(\Cstar U_s)}{\log(3s/4)}\le\alpha
       \le\frac{-\log(L_s/\Cstar)}{\log(7s/8)},
       \qquad U_s\lesssim s^{-\alpha},\quad L_s\gtrsim s^{-\alpha}
\]
are available. Only the first assertion is used in deciding whether to accept an interval.

\subsection{Finite choices}

Use $\Cstar$ in \eqref{big}, $U_s$ in \eqref{us}, and $L_{s,m}$ in \eqref{lowercut}. For the approach distance in $U_s$ use \eqref{vispar}, \eqref{levpar}, \eqref{grid} and \eqref{rho}, in that order. The continuum expectations are enclosed by \eqref{support}--\eqref{lp}, with the integral bounds in Section~\ref{finite}. In particular, they do not appear as exact real inputs to a rational operation.

Here are conventions for making a single choice whenever there are several valid enclosures. They may be varied throughout, yielding series with the same value and error bound. Choose the first successful integer when increasing a positive index, and the first successful inverse power of two when decreasing a tolerance. For a fixed accuracy request one may enumerate finite enclosure data in order of total binary length, using lexicographic order at equal lengths. Such data specify the constraint index, net spacings, rational approximations, truncations and subdivisions together with upper and lower rational bounds for the finite arithmetic. Use, for example, nonnegative integer codes consisting of the length in unary followed by a zero and the binary expansion, with zero written as a single digit. Encode signed integers by doubling nonnegative integers and sending $-n$ to $2n-1$ for $n>0$. Rationals use reduced numerator and positive denominator, and lists start with their length. Use the order of the operations in Sections~\ref{finite} and \ref{compact}, taking products and finite nets in lexicographic order. Discard incomplete bounds.

The checks on a proposed enclosure involve only finite inequalities. One can use rational rectangular subdivisions for the Gaussian integrals, bounding the density on each box by its extremal values rounded outwards. Use bisection for square roots, the exponential series with its geometric tail once the successive ratio is at most $1/2$, and the alternating arctangent series at one for $\pi/4$. For $x>0$ use
\[
        \log x=2\sum_{i\ge0}\frac{y^{2i+1}}{2i+1},
                     \qquad y=(x-1)/(x+1),
\]
with an absolute geometric bound on the remainder. Truncation orders can be included in the finite data. For the spherical parametrizations of Section~\ref{tests}, use Taylor polynomials on a bounded interval with the derivative bound one for sine and cosine. For first crossings of spheres by rational polygons one can use the quadratic formula on each segment with exact rational comparisons of squared distances. For tests of transcendental bounds only strict inequalities certified by rational intervals are needed. An unresolved comparison on an integration box can always be charged the full range as in Lemma~\ref{evaluate}. The existence of successful finite data follows from the termination proofs, so this convention requires no decision about whether a more economical choice of bounds might work.

\subsection{Definition of the rational terms}

For a given $j\ge1$, take rounds $m=20,21,\ldots$ and in each round take $k=20,\ldots,m$ in increasing order. At a pair $(m,k)$ put $s=2^k$.
\begin{enumerate}
\item Obtain a rational upper bound $u$ for $U_s$ and a nonnegative rational lower bound $l$ for $L_{s,m}$ with errors at most $2^{-m}$, using the first successful enclosures. A negative lower endpoint may be replaced by zero. If $l=0$, proceed to the next pair.
\item Form the interval
\begin{equation}\label{trial}
       \left[2+\frac{\log(l/\Cstar)}{\log(7s/8)},\quad
             2+\frac{\log(\Cstar u)}{\log(3s/4)}\right].
\end{equation}
Enclose its endpoints outwards by rationals with error at most $2^{-m}$ each.
\item If the resulting rational width is less than $2^{1-j}$, define $b_j$ to be the midpoint of the rational interval and stop. Otherwise proceed to the next pair.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{main}]
Every tested interval \eqref{trial} contains $\beta=2-\alpha$ by Theorem~\ref{interval}, monotonicity of logarithms and $l\le L_s$. To prove termination, first use the exact $U_s,L_s$ for large $s$. By \eqref{bounds} one has
\[
             U_s\ge \Cstar^{-1}(3s/4)^{-\alpha},\qquad
             L_s\le \Cstar(7s/8)^{-\alpha}.
\]
With Propositions~\ref{up} and \ref{low} these show both probabilities, or in the case of $U_s$ the augmented expectation, are comparable to $s^{-\alpha}$. Both logarithmic denominators in \eqref{trial} equal $\log s+O(1)$. Thus the ideal width is $O(1/\log s)$ and tends to zero.

Fix $k$ with $L_s>0$ and ideal width strictly less than $2^{1-j}$. At this fixed $k$, as $m\to\infty$ the lower estimates $l$ tend to $L_s$ by \eqref{lowercut} and the error tolerance. They are eventually positive. The upper estimates tend to $U_s>0$. Continuity of logarithms and vanishing rounding error therefore give a successful test unless one was already found. Only finite evaluations precede it. This proves termination and $|b_j-\beta|\le2^{-j}$. Finally
\[
                |b_{j+1}-b_j|\le2^{-j}+2^{-j-1}
\]
proves the absolute tail bound. The partial sums telescope to $b_j$, proving \eqref{series}.
\end{proof}

\subsection{Scope}

The series determines the exponent in \eqref{defbeta} and hence the almost sure dimension of the limiting range. CCLS, Theorem A$'$, identifies that same limiting range law for several further networks under its hypotheses. Consequently the value also gives the dimension of those limiting ranges in a centered ball after the specified normalization. Equality of limiting range laws does not imply equality of the growth exponents of the discrete path lengths on those networks.

The stopping rule is qualitative in complexity. Even the fixed factor \eqref{big} makes short numerical intervals expensive, and the annulus tests and finite nets have much larger costs. No complexity bound, improved decimal estimate or arithmetic classification of $\beta$ is claimed. The useful feature of the construction is that every accepted interval has a justification independent of any unknown rate of convergence.

\section*{Methodology}
OpenAI Codex, using GPT-6, developed the argument under human direction, searched the literature and prepared this manuscript. Several AI agents examined parts of the initial proof. A separate AI review examined the expanded arguments for hitting, law reconstruction, escape comparisons and termination. No numerical evidence, independent human verification or formal verification is claimed.

\end{document}